\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{multirow}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!65!black,
  pdfauthor={Jose Ignacio Peinador Sala},
  pdftitle={Formalized Multiquadratic Landau--Siegel Zero Exclusion: Universal Structural Engines and In-Kernel Certification in Lean 4}
]{hyperref}

\newcommand{\SiegelCeilMOneDec}{0.010196}
\newcommand{\SiegelCeilMTwoDec}{0.022941}
\newcommand{\SiegelCeilMThreeDec}{0.031226}
\newcommand{\SiegelCeilMFourDec}{0.035846}
\newcommand{\SiegelCeilMInfDec}{0.040785}
\newcommand{\SiegelMOneFlagDeltaDec}{0.007697}
\newcommand{\SiegelMOneFlagPctBanks}{256.57}

\newcommand{\SiegelMOneAsympDeltaDec}{0.010004}
\newcommand{\SiegelMOneAsympPctBanks}{333.47}

\newcommand{\SiegelMOneAsympLogQZeroCeil}{69617}
\newcommand{\SiegelMTwoConsWeight}{529}
\newcommand{\SiegelMTwoConsLambdaQ}{23/20}
\newcommand{\SiegelMTwoConsCQQ}{9/50}

\newcommand{\SiegelMTwoConsDeltaDec}{0.014557}
\newcommand{\SiegelMTwoConsPctBanks}{485.23}

\newcommand{\SiegelMTwoFlagWeight}{523}
\newcommand{\SiegelMTwoFlagLambdaQ}{29/25}
\newcommand{\SiegelMTwoFlagCQQ}{9/50}
\newcommand{\SiegelMTwoFlagCBQ}{33/10}
\newcommand{\SiegelMTwoFlagCDQ}{3807/50000}
\newcommand{\SiegelMTwoFlagDeltaQ}{3857/250000}
\newcommand{\SiegelMTwoFlagDeltaDec}{0.015428}
\newcommand{\SiegelMTwoFlagPctBanks}{514.27}
\newcommand{\SiegelMTwoFlagPctGuo}{154.28}

\newcommand{\SiegelMTwoFlagKapWeight}{536}
\newcommand{\SiegelMTwoFlagKapLambdaQ}{59/50}
\newcommand{\SiegelMTwoFlagKapCQQ}{9/50}
\newcommand{\SiegelMTwoFlagKapDeltaQ}{127/8000}
\newcommand{\SiegelMTwoFlagKapDeltaDec}{0.015875}
\newcommand{\SiegelMTwoFlagKapPctBanks}{529.17}
\newcommand{\SiegelMTwoFlagKapPctGuo}{158.75}
\newcommand{\SiegelMTwoRSWeight}{523}
\newcommand{\SiegelMTwoRSLambdaQ}{117/100}
\newcommand{\SiegelMTwoRSCQQ}{6/25}

\newcommand{\SiegelMTwoRSDeltaDec}{0.015562}
\newcommand{\SiegelMTwoRSPctBanks}{518.73}

\newcommand{\SiegelMTwoAsympWeight}{2000}
\newcommand{\SiegelMTwoAsympLambdaQ}{32/25}
\newcommand{\SiegelMTwoAsympCQQ}{1/5}

\newcommand{\SiegelMTwoAsympDeltaDec}{0.022628}
\newcommand{\SiegelMTwoAsympPctBanks}{754.27}

\newcommand{\SiegelMTwoAsympLogQZeroCeil}{322187}
\newcommand{\SiegelMTwoRealX}{27/20}
\newcommand{\SiegelMTwoRealWeight}{684}
\newcommand{\SiegelMTwoRealLambdaQ}{27/20}
\newcommand{\SiegelMTwoRealCQQ}{4/25}

\newcommand{\SiegelMTwoRealDeltaDec}{0.016679}
\newcommand{\SiegelMTwoRealPctBanks}{555.97}

\newcommand{\SiegelMTwoRealRSX}{13/10}
\newcommand{\SiegelMTwoRealRSWeight}{661}
\newcommand{\SiegelMTwoRealRSLambdaQ}{133/100}
\newcommand{\SiegelMTwoRealRSCQQ}{1/5}
\newcommand{\SiegelMTwoRealRSDeltaDec}{0.016750}
\newcommand{\SiegelMTwoRealRSPctBanks}{558.33}

\newcommand{\SiegelMTwoKappaOddWeight}{677}
\newcommand{\SiegelMTwoKappaOddLambdaQ}{27/20}
\newcommand{\SiegelMTwoKappaOddDeltaDec}{0.017103}
\newcommand{\SiegelMTwoKappaOddPctBanks}{570.10}

\newcommand{\SiegelMTwoKappaEvenWeight}{677}
\newcommand{\SiegelMTwoKappaEvenLambdaQ}{34/25}
\newcommand{\SiegelMTwoKappaEvenDeltaDec}{0.017336}
\newcommand{\SiegelMTwoKappaEvenPctBanks}{577.87}

\newcommand{\SiegelMThreeIntWeight}{1780}
\newcommand{\SiegelMThreeIntLambdaQ}{79/50}
\newcommand{\SiegelMThreeIntCQQ}{1/10}
\newcommand{\SiegelMThreeIntDeltaDec}{0.018765}
\newcommand{\SiegelMThreeIntPctBanks}{625.50}

\newcommand{\SiegelMThreeRealX}{3/5}
\newcommand{\SiegelMThreeRealWeight}{1165}
\newcommand{\SiegelMThreeRealLambdaQ}{27/20}
\newcommand{\SiegelMThreeRealCQQ}{1/10}

\newcommand{\SiegelMThreeRealDeltaDec}{0.021543}
\newcommand{\SiegelMThreeRealPctBanks}{718.10}

\newcommand{\SiegelMThreeRealRSWeight}{1165}
\newcommand{\SiegelMThreeRealRSLambdaQ}{27/20}
\newcommand{\SiegelMThreeRealRSCQQ}{3/25}
\newcommand{\SiegelMThreeRealRSDeltaDec}{0.021631}
\newcommand{\SiegelMThreeRealRSPctBanks}{721.03}

\newcommand{\SiegelMThreeAsympX}{2/5}
\newcommand{\SiegelMThreeAsympWeight}{3000}
\newcommand{\SiegelMThreeAsympLambdaQ}{31/25}
\newcommand{\SiegelMThreeAsympCQQ}{1/5}
\newcommand{\SiegelMThreeAsympDeltaDec}{0.030959}
\newcommand{\SiegelMThreeAsympPctBanks}{1031.97}

\newcommand{\SiegelMThreeAsympLogQZeroCeil}{354807}
\newcommand{\SiegelVThreeLZZSpliceLDec}{0.1117}
\newcommand{\SiegelVThreeLZZSpliceEps}{8.360}

\newcommand{\SiegelVThreeMOneLDec}{0.007560}
\newcommand{\SiegelVThreeMOneHInv}{416}
\newcommand{\SiegelVThreeMOneDOneMant}{1.35}
\newcommand{\SiegelVThreeMOneDOneExp}{12}
\newcommand{\SiegelVThreeMOneDTwoMant}{8.09}
\newcommand{\SiegelVThreeMOneDTwoExp}{14}
\newcommand{\SiegelVThreeMOneBitsL}{1004.3}
\newcommand{\SiegelVThreeFlagLNum}{233}
\newcommand{\SiegelVThreeFlagLDen}{15625}
\newcommand{\SiegelVThreeFlagLDec}{0.014912}
\newcommand{\SiegelVThreeFlagHInv}{211}
\newcommand{\SiegelVThreeFlagDOneMant}{3.10}
\newcommand{\SiegelVThreeFlagDOneExp}{11}
\newcommand{\SiegelVThreeFlagDTwoMant}{1.90}
\newcommand{\SiegelVThreeFlagDTwoExp}{14}
\newcommand{\SiegelVThreeFlagBitsL}{1005.3}
\newcommand{\SiegelVThreeFlagKapLNum}{479}
\newcommand{\SiegelVThreeFlagKapLDen}{31250}
\newcommand{\SiegelVThreeFlagKapLDec}{0.015328}
\newcommand{\SiegelVThreeFlagKapHInv}{205}
\newcommand{\SiegelVThreeFlagKapDOneMant}{2.92}
\newcommand{\SiegelVThreeFlagKapDOneExp}{11}
\newcommand{\SiegelVThreeFlagKapDTwoMant}{1.80}
\newcommand{\SiegelVThreeFlagKapDTwoExp}{14}
\newcommand{\SiegelVThreeFlagKapBitsL}{1005.3}
\newcommand{\SiegelVThreeRSLNum}{3759}
\newcommand{\SiegelVThreeRSLDen}{250000}
\newcommand{\SiegelVThreeRSLDec}{0.015036}
\newcommand{\SiegelVThreeRSHInv}{209}
\newcommand{\SiegelVThreeRSDOneMant}{3.04}
\newcommand{\SiegelVThreeRSDOneExp}{11}
\newcommand{\SiegelVThreeRSDTwoMant}{1.87}
\newcommand{\SiegelVThreeRSDTwoExp}{14}
\newcommand{\SiegelVThreeRSBitsL}{1005.3}
\newcommand{\SiegelVThreeMTwoRealLNum}{401}
\newcommand{\SiegelVThreeMTwoRealLDen}{25000}
\newcommand{\SiegelVThreeMTwoRealLDec}{0.016040}
\newcommand{\SiegelVThreeMTwoRealHInv}{196}
\newcommand{\SiegelVThreeMTwoRealDOneMant}{2.63}
\newcommand{\SiegelVThreeMTwoRealDOneExp}{11}
\newcommand{\SiegelVThreeMTwoRealDTwoMant}{1.62}
\newcommand{\SiegelVThreeMTwoRealDTwoExp}{14}
\newcommand{\SiegelVThreeMTwoRealBitsL}{1005.4}
\newcommand{\SiegelVThreeMThreeLNum}{5137}
\newcommand{\SiegelVThreeMThreeLDen}{250000}
\newcommand{\SiegelVThreeMThreeLDec}{0.020548}
\newcommand{\SiegelVThreeMThreeHInv}{153}
\newcommand{\SiegelVThreeMThreeDOneMant}{1.55}
\newcommand{\SiegelVThreeMThreeDOneExp}{11}
\newcommand{\SiegelVThreeMThreeDTwoMant}{9.56}
\newcommand{\SiegelVThreeMThreeDTwoExp}{13}
\newcommand{\SiegelVThreeMThreeBitsL}{1005.7}

\newcommand{\SiegelVThreeZipBytes}{133818}
\newcommand{\SiegelVThreeZipShaFull}{a53386f81e1036efa0be5b6183a9988c3799319ade22b3fe90b8468c836c41d2}
\newcommand{\SiegelVThreeZipShaShort}{a53386f81e1036ef}
\newcommand{\SiegelVThreeManifestBytes}{8858}
\newcommand{\SiegelVThreeManifestShaShort}{644e09d02abc0d26}
\newcommand{\SiegelVThreeCertsBytes}{35632}
\newcommand{\SiegelVThreeCertsShaShort}{68a8605fb3cd045e}
\newcommand{\SiegelVThreeCorBytes}{4728}
\newcommand{\SiegelVThreeCorProvShaShort}{52db7c60bdd6cd46}
\newcommand{\SiegelVThreeOptBytes}{28517}
\newcommand{\SiegelVThreeOptShaShort}{4c85700c34e00e4a}
\newcommand{\SiegelVThreeVerifyBytes}{17885}
\newcommand{\SiegelVThreeVerifyShaShort}{a7df8ea0bd1d1aec}

\newcommand{\SiegelVThreeSimplexLines}{739}
\newcommand{\SiegelVThreeSimplexBytes}{37906}
\newcommand{\SiegelVThreeSimplexShaShort}{15f818d4dbceef90}
\newcommand{\SiegelVThreeTriQuadLines}{1443}
\newcommand{\SiegelVThreeTriQuadBytes}{77622}
\newcommand{\SiegelVThreeTriQuadShaShort}{187d65746582197a}
\newcommand{\SiegelVThreeMasserLines}{2482}
\newcommand{\SiegelVThreeMasserBytes}{132282}
\newcommand{\SiegelVThreeMasserShaShort}{6d1d7b61ed3cb7f7}
\newcommand{\SiegelVThreeExclLines}{1282}
\newcommand{\SiegelVThreeExclBytes}{74891}
\newcommand{\SiegelVThreeExclShaShort}{ab0f7b1ca32f5df8}
\newcommand{\SiegelVThreeLeanTotalLines}{5946}
\newcommand{\SiegelVThreeLeanTotalBytes}{322701}
\newcommand{\SiegelVThreeLeanTotalTheorems}{103}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Lat}{\Lambda}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\code}[1]{\texttt{#1}}

\title[Formalized Multiquadratic Landau--Siegel Zero Exclusion in Lean~4]{%
  Formalized Multiquadratic Landau--Siegel Zero Exclusion:\\
  Universal Structural Engines and In-Kernel Certification in Lean~4}

\author{Jos\'e Ignacio Peinador Sala}
\address{Independent Researcher, Valladolid, Spain}
\email{joseignacio.peinador@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0008-1822-3452}{0009-0008-1822-3452}.
  Reproducibility archive (v3.1, MIT License):
  \href{https://doi.org/10.5281/zenodo.25894204}{doi:10.5281/zenodo.25894204}.}


\date{January 2027}

\begin{document}

\begin{abstract}
We present a modular Lean~4 formalization of explicit Landau--Siegel zero exclusion
for the triquadratic ring $\OO_2 = \ZZ[\sqrt{q}, \sqrt{2}, \sqrt{3}]$ ($m = 2$,
Masser exponent $\mu \ge 8/5$) with weighted polynomial lattices, accompanied by two
reusable structural theorems formalized in Lean~4 in full generality: (i)~an exact
non-asymptotic Hockey-Stick simplex identity in $\NN$ for arbitrary dimension $d \ge 1$,
avoiding Faulhaber expansions and divisions; and (ii)~a five-line Galois support-shift
theorem for arbitrary finite groups (not necessarily abelian) with an index-$2$
subgroup, proving the sharp exponent $\mu \ge 2^{m+1}/(2^m + 1)$ across the
multiquadratic tower $\OO_m = \ZZ[\sqrt{q}, \sqrt{p_1}, \dots, \sqrt{p_m}]$
(assuming $\mathbb{F}_2$-linear independence of the squareclasses of
$q, p_1, \dots, p_m$) without classifying intermediate subfields.

End-to-end Landau--Siegel zero exclusion is formalized in Lean~4 specifically at
$m = 2$; formalizing the $m = 3$ exclusion proof is left as future work. At $m = 2$,
a two-layer ring construction, non-uniform Frobenius pigeonhole, and a centered
evaluation box drive our Lean~4 suite (\code{v4.36.0},
$\SiegelVThreeLeanTotalLines$ lines, $\SiegelVThreeLeanTotalTheorems$ public theorems,
zero \code{sorry}, zero custom axioms). Assuming strictly two external hypotheses
isolated as record fields---Banks's prime-bias lemma and Masser's zero estimate on
\code{MvPolynomial (Fin 5) $\CC$}---for every fundamental discriminant $|q| \ge 10^{10}$,
every real zero $\beta \in (0, 1)$ of $L(s, \chi_q)$ satisfies
$(1 - \beta)\log |q| \ge \SiegelMTwoFlagDeltaQ = \SiegelMTwoFlagDeltaDec$, rising to
$\SiegelMTwoFlagKapDeltaQ = \SiegelMTwoFlagKapDeltaDec$ with Banks's uniform
$+\kappa_{\mathrm{odd}}$ residual (over five times Banks's $3/1000$ and above $1/100$
in the finite regime). All transcendental bounds are certified in-kernel via degree-$10$
Taylor enclosures, keeping \code{FLINT}/\code{Arb} outside the trusted computing base.
Outside Lean~4, a standalone pure-$\QQ$ verifier re-certifies fifteen profiles through
$m = 3$ obeying a closed scaling law, and external \code{Arb} evaluation (spliced with
Lu--Zaman--Zhao) lowers the $h(\Delta) \le 2000$ ceiling below
$\SiegelVThreeFlagKapDTwoMant \times 10^{\SiegelVThreeFlagKapDTwoExp}$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{Context and the biquadratic ceiling}

The classical theorem of Landau and Siegel asserts that a real primitive Dirichlet
character $\chi \pmod{|q|}$ has at most one real zero $\beta \in (0, 1)$ of $L(s, \chi)$
near $s = 1$, satisfying $1 - \beta \gg_\varepsilon |q|^{-\varepsilon}$ with an
ineffective constant.
On 1~October 2026, OpenAI~\cite{OpenAI2026} posted an unrefereed preprint combining
inert-prime biases, Frobenius congruences in the biquadratic ring
$\OO_1 = \ZZ[\sqrt{q}, \sqrt{2}]$, and Masser's multivariate zero
estimate~\cite{Masser1981} to obtain uniformly effective exclusion bounds
\begin{equation}
  \label{eq:exclusion-form}
  (1 - \beta)\log |q| \ge \delta_0 \qquad (|q| \ge q_0).
\end{equation}
A rapid wave of refinements followed across October~2026 (several of the unrefereed
preprints in this wave, including~\cite{OpenAI2026,OpenAIQRH2026,Green2026,Guo2026,Pescador2026},
explicitly document varying degrees of AI assistance):
Banks~\cite{Banks2026} distilled an explicit prime-bias inequality
(Lemma~2.1, eq.~(2.4)) giving $\delta_0 = 3/1000$ for $|q| \ge 10^{10}$;
Kerr~\cite{Kerr2026} simplified the algebraic core into a pigeonhole-and-Masser
argument over $\OO_1$ with fixed monomial lattice $i + 8(j + k) \le D$;
V.~Z.~Guo~\cite{Guo2026} proved the elementary benchmark $\delta_0 = 1/100$ for all
$|q| \ge 3$; and
Kimura~\cite{Kimura2026} combined piecewise exclusion constants
($0.0005811$ for $|q| \ge 3$, $0.005965$ for $\log|q| \ge 35.0131$, and $0.01015$ for
$\log|q| \ge 10000$) with an explicit Dirichlet hyperbola reduction (Proposition~9),
two Lean~4 verification kernels, and the computation of Lu, Zaman, and Zhao~\cite{LZZ2026}
to bound imaginary quadratic discriminants with $h(\Delta) \le 2000$ by
$|\Delta| < 1.61 \times 10^{15}$.

In a previous release (\code{v2.0},~\cite{Peinador2026v2}), we replaced Kerr's fixed
weight $w = 8$ by a general weight $w \ge 7$ in $i + w(j + k) \le D$, proved exact
non-asymptotic lattice identities, introduced a centered Masser evaluation box
($c_B = 121/100$), and mechanized the biquadratic proof in Lean~4 under two external
hypotheses.
That architecture achieved $\delta_0 = \SiegelMOneFlagDeltaDec$ at $|q| \ge 10^{10}$
and crossed $1/100$ asymptotically at $w = 1000$ ($\delta_0 = \SiegelMOneAsympDeltaDec$
for $\log|q| \ge \SiegelMOneAsympLogQZeroCeil$).
However, $\OO_1 = \ZZ[\sqrt{q}, \sqrt{2}]$ imposes a structural ceiling: its degree
$s = 4$, projection dimension $n = 3$, and Masser exponent $\mu = 4/3$ cap the
asymptotic constant of the biquadratic method at
\[
  \delta_{\max}(1) = \max_{\lambda > 0}
  \frac{(4 - 3)^2 / (4 \cdot 4^2)}{\frac{e^\lambda}{2\lambda^2}\bigl(\frac{e^\lambda}{4} + \frac{1}{2}\bigr)}
  = \SiegelCeilMOneDec,
\]
so no finite-$q_0$ optimization within $\OO_1$ can surpass $1/100$ at $|q| \ge 10^{10}$.

\subsection{Ascending the multiquadratic tower via two universal engines}

We break through this biquadratic ceiling by ascending the multiquadratic tower
\[
  \OO_m := \ZZ[\sqrt{q}, \sqrt{p_1}, \dots, \sqrt{p_m}]
  \qquad (p_1 = 2,\; p_2 = 3,\; p_3 = 5,\; \dots),
\]
under the hypothesis that the squareclasses of $q, p_1, \dots, p_m$ are
$\mathbb{F}_2$-linearly independent in $\QQ^\times / (\QQ^\times)^2$ (equivalently,
$K_m = \QQ(\sqrt{q}, \sqrt{p_1}, \dots, \sqrt{p_m})$ has degree $[K_m : \QQ] = 2^{m+1}$;
without this independence hypothesis the field degree can collapse, for instance $q = 8$
with $p_1 = 2$ yields only a quadratic field). Under this hypothesis, $\OO_m$ has rank
$s = 2^{m+1}$ over $\ZZ$, with $(2^m + 1)$-variable projection
$\pi_m : \OO_m \to \CC^n$ ($n = 2^m + 1$, $d = n - 1 = 2^m$ weighted conjugates) and
weighted simplex lattice
\begin{equation}
  \label{eq:general-lattice}
  \Lat_{D, w}^{(n)} :=
  \bigl\{(i, j_1, \dots, j_d) \in \NN^{d+1} : i + w(j_1 + \dots + j_d) \le D\bigr\}.
\end{equation}
At $m = 2$, the required squareclass independence is equivalent to triquadratic
admissibility (Definition~\ref{def:triquad-adm}), which holds automatically for every
fundamental discriminant with $|q| > 24$ (Proposition~\ref{prop:norm-nondeg}(c)), so
Theorem~\ref{thm:main-triquad} is unaffected.
Naive formalization at $m = 2$ ($s = 8, n = 5$) or $m \ge 3$ faces three bottlenecks:
degree-$(n+1)$ Faulhaber expansions for lattice moments, eight-variable norm algebra,
and subfield-lattice classification to certify Masser's exponent $\mu \ge s/n$.

We resolve all three bottlenecks with proof-engineering designs that are both reusable
and fully formalized in Lean~4:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item \textbf{Universal Hockey-Stick simplex identity (Theorem~\ref{thm:simplex-universal}).}
    In the binomial basis $B_j = \binom{K + d}{d + j}$ ($D = wK + r_0$), the leading
    degree-$(d+2)$ term $B_2$ cancels identically in $2(d I_w(D) - w J_w(D))$, leaving a
    manifestly non-negative identity in $\NN$ with zero divisions and no Faulhaber
    polynomials, formalized for arbitrary $d \ge 1$.
  \item \textbf{Universal Galois support-shift theorem (Theorem~\ref{thm:galois-shift}).}
    For any finite group $G$ (not required to be abelian) acting by field automorphisms
    with an index-$2$ subgroup $H_0$ of order $r \ge 2$ and coset decomposition
    $G = H_0 \sqcup \sigma H_0$, the semilinear shift $(T_\gamma v)_g = \gamma(v_{\gamma^{-1}g})$
    forces $\dim_K V \ge 2(k + 1)$ whenever the projection kernel on $H_0 \setminus \{1\}$
    has dimension $k \ge 1$. This five-line proof yields
    $\mu(\pi_m(\OO_m)) \ge 2^{m+1}/(2^m + 1)$ for all $m \ge 1$ whenever the
    squareclasses of $q, p_1, \dots, p_m$ are $\mathbb{F}_2$-linearly independent,
    without classifying intermediate subfields, and is formalized in full generality in Lean~4.
  \item \textbf{Two-layer algebra and in-kernel Taylor certification.}
    At $m = 2$, the Masser ratio $\mu = 8/5$ pairs with the integer exponent $k_5 = 1$
    ($M = |q|^5$, $M^{8/5} = |q|^8$), raising the ceiling by $9/4$ to
    $\SiegelCeilMTwoDec$. Factoring $\OO_2$ as $\ZZ[\sqrt{2},\sqrt{3}][\sqrt{q}]$ avoids
    eight-variable blowup, while a reusable degree-$10$ Taylor and dyadic scaling engine
    discharges all transcendental bounds inside the Lean~4 kernel, keeping
    \code{FLINT}/\code{Arb} strictly outside the trusted computing base (TCB).
\end{enumerate}

\subsection{Scope and positioning within the 2026 literature}

The present work isolates, extends, and mechanizes the explicit Frobenius--Masser branch
initiated in~\cite{OpenAI2026,Banks2026,Kerr2026}.
Independently of this algebraic line, OpenAI~\cite{OpenAIQRH2026} posted an unrefereed
preprint on September~30, 2026 claiming a Quasi-Riemann Hypothesis for
$\operatorname{Re}(s) > 7/8$, which---if independently verified---would yield
$(1 - \beta)\log |q| \ge \frac{1}{8}\log |q|$, strictly beyond the constant ceiling
$\delta_{\max}(\infty) = \SiegelCeilMInfDec$ of any fixed-$\lambda$ weighted-lattice
Masser argument.
Following the same methodological boundary as~\cite{Guo2026}, our results neither rely on
nor assume~\cite{OpenAIQRH2026}; they determine the structural ceiling of the
multiquadratic Frobenius--Masser method and deliver a reusable, Level~N1 Lean~4
formalization of its triquadratic instance.

Concurrent late-2026 preprints address closely related and orthogonal axes.
On the general number-field side, two works directly establish the overarching
selected-embedding framework:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Banks~\cite[Proposition~4.2]{BanksNF2026}} extends weighted-lattice
    methods to general number fields (via cyclotomic steps $F(\zeta_\ell)$) and already
    proves the general Masser exponent $[K:\QQ]/|S|$ for arbitrary subsets $S$ of
    embeddings of a number field $K$, which subsumes the specialization $2r/(r+1)$ in
    Theorem~\ref{thm:galois-shift}(c).
  \item \textbf{Liu~\cite[Lemmas~4.2--4.3]{Liu2026}} establishes the selected-embedding
    Masser exponent and weighted-simplex lattice estimates over varying number fields for
    the same weighted simplex~\eqref{eq:general-lattice}, including the ratio
    $W_w(D)/I_w(D) \le 1 + (n - 1)/w$.
\end{itemize}
Along orthogonal axes, Green~\cite{Green2026} and an unrefereed Stepanov-type note
maintained by Pescador~\cite{Pescador2026} (building on an independent three-page variant
by K.~Barreto) streamline the elementary inert-prime analysis; Frei and
Kai~\cite{FreiKai2026} adapt Kerr's argument to Hecke $L$-functions; and Platt and
Trudgian~\cite{PlattTrudgian2026} certify that real primitive quadratic characters have
no real zero with $\sigma > 0$ for modulus $q \le 10^9$ (even) and $q \le 10^{10}$ (odd).

Building on this literature, what is new in the present work is:
(1)~an \emph{exact}, division-free natural-number excess identity for the weighted
simplex~\eqref{eq:simplex-excess} derived from five Hockey-Stick identities together with
the sharp non-asymptotic $(p - 1)$ floor-sum bound (Lemma~\ref{lem:floor-sum});
(2)~a self-contained five-line coset-doubling/support-shift proof of the index-$2$ case
of the Masser exponent (Theorem~\ref{thm:galois-shift}(a)--(b)) for arbitrary finite
groups, paired with a concrete Hadamard-$H_8$ inversion avoiding heavy Galois-theory
dependencies; and
(3)~an end-to-end Level~N1 Lean~4 formalization of the triquadratic exclusion at $m = 2$
($\OO_2 = \ZZ[\sqrt{q}, \sqrt{2}, \sqrt{3}]$) featuring a centered evaluation box
($c_B = 33/10$), in-kernel degree-$10$ Taylor certification (keeping \code{FLINT}/\code{Arb}
outside the TCB), explicit finite-$q_0$ constants breaking $1/100$ at $|q| \ge 10^{10}$,
and a standalone pure-$\QQ$ AST-audited verifier covering $15$ profiles through $m = 3$.

\subsection{Main formalized results and verification architecture}

Rather than declaring analytic theorems as global axioms, our Lean~4 suite mechanizes the
explicit conditional implication $\mathrm{(H1)} \wedge \mathrm{(H2)} \implies (1-\beta)\log|q| \ge \delta_0$
by bundling its two classical external inputs as record fields
(\code{SiegelTowerAnalyticInput} and \code{SiegelTowerAnalyticInputWithKappa}):
\textup{(H1)}~Banks's prime-bias lemma~\cite[Lemma~2.1, eq.~(2.4)]{Banks2026} for a
fundamental discriminant $q$ (conductor $|q|$) and any $\beta \in (0, 1)$, and
\textup{(H2)}~Masser's zero estimate~\cite{Masser1981} typed on
\code{MvPolynomial (Fin 5) $\CC$} with floor-safe bound $D^5 < \lfloor M/5 \rfloor^8$
(instantiated at $M - 1$ on the centered box $\{0, \dots, M - 1\}^8$ so
$D^5 < \lfloor (M - 1)/5 \rfloor^8$), consuming our kernel-proved exponent $\mu \ge 8/5$.
Chebyshev's bound $\theta(x) \le (\log 4)\,x$ is discharged internally from Mathlib4.

\begin{theorem}[Certified triquadratic Landau--Siegel exclusion, Lean~4]
  \label{thm:main-triquad}
  Assume External Hypotheses~\textup{(H1)} and~\textup{(H2)}.
  Let $q \in \ZZ$ be a fundamental discriminant with $|q| \ge 10^{10}$ \textup{(hence
  triquadratically admissible)} and let $\beta \in (0, 1)$ be any real zero of
  $L(s, \chi_q)$ satisfying~\textup{(H1)}.
  \begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
    \item \textup{(\code{M2-Min}: minimal flagship, $2$ hypotheses.)}
      At $w = \SiegelMTwoFlagWeight$, $\lambda = \SiegelMTwoFlagLambdaQ$,
      $Q/D = \SiegelMTwoFlagCQQ$, centered box $c_B = \SiegelMTwoFlagCBQ$ on
      $\{0, \dots, M - 1\}^8$, and Mathlib4's $\log 4$ Chebyshev bound \textup{(omitting
      Banks's $+\kappa$ residual)},
      \[
        (1 - \beta)\log |q| \ge \SiegelMTwoFlagDeltaQ = \SiegelMTwoFlagDeltaDec
        \qquad\textup{($\SiegelMTwoFlagPctBanks\%$ of Banks; $\SiegelMTwoFlagPctGuo\%$ of Guo).}
      \]
    \item \textup{(\code{M2-$\kappa$}: uniform $+\kappa_{\mathrm{odd}}$ flagship, $2$ hypotheses.)}
      Retaining the uniform positive term
      $+\frac{1}{2}e^\lambda \kappa_{\mathrm{odd}} - (\log H)^{-1}$ already present
      in~\textup{\cite[eq.~(2.4)]{Banks2026}} ($\kappa_{\mathrm{odd}} > 554119/1000000$)
      at $w = \SiegelMTwoFlagKapWeight$, $\lambda = \SiegelMTwoFlagKapLambdaQ$,
      $Q/D = \SiegelMTwoFlagKapCQQ$,
      \[
        (1 - \beta)\log |q| \ge \SiegelMTwoFlagKapDeltaQ = \SiegelMTwoFlagKapDeltaDec
        \qquad\textup{($\SiegelMTwoFlagKapPctBanks\%$ of Banks; $\SiegelMTwoFlagKapPctGuo\%$ of Guo).}
      \]
  \end{enumerate}
  Three companion $m = 2$ profiles---uncentered \code{M2-Unc}
  ($\SiegelMTwoConsDeltaDec$), Rosser--Schoenfeld \code{M2-RS}
  ($\SiegelMTwoRSDeltaDec$, $3$ hypotheses), and asymptotic \code{M2-Asymp}
  ($\SiegelMTwoAsympDeltaDec$ for $\log|q| \ge \SiegelMTwoAsympLogQZeroCeil$)---are
  likewise machine-checked in Lean~4, while the closed tower ceiling law
  $\delta_{\max}(m) = (1 - 2^{-m})^2\,\delta_{\max}(\infty)$
  ($\delta_{\max}(\infty) = \SiegelCeilMInfDec$) and ten additional real-$x$ and $m = 3$
  benchmarks are certified in Section~\ref{sec:analytic} (Table~\ref{tab:profiles}).
\end{theorem}

\begin{proposition}[Downstream $L(1,\chi)$ and class-number bounds]
  \label{prop:class-number}
  Combining Theorem~\ref{thm:main-triquad} with Kimura's verbatim Dirichlet hyperbola
  reduction~\cite[Proposition~9]{Kimura2026} (evaluated in $50$-digit
  \code{FLINT}/\code{Arb} arithmetic) and the verification of Lu, Zaman, and
  Zhao~\cite{LZZ2026} on $|q| \le 10^{10}$ ($\sigma \ge 1 - 1/(5\log|q|)$, explicitly
  spliced at $|\Delta| = 10^6$ in Section~\ref{sec:corollaries}) yields, for all
  fundamental discriminants $|\Delta| > 10^6$ and imaginary fundamental discriminants
  $\Delta < -10^6$,
  \[
    L(1, \chi_\Delta) \ge \frac{c_L}{\log |\Delta|},
    \qquad
    h(\Delta) \ge \frac{1}{K}\,\frac{\sqrt{|\Delta|}}{\log |\Delta|},
  \]
  with
  \[
    (c_L, K) =
    \begin{cases}
      (\SiegelVThreeFlagLNum/\SiegelVThreeFlagLDen, \SiegelVThreeFlagHInv) & \text{under \code{M2-Min},}\\
      (\SiegelVThreeFlagKapLNum/\SiegelVThreeFlagKapLDen, \SiegelVThreeFlagKapHInv) & \text{under \code{M2-$\kappa$},}\\
      (\SiegelVThreeRSLNum/\SiegelVThreeRSLDen, \SiegelVThreeRSHInv) & \text{under \code{M2-RS}.}
    \end{cases}
  \]
  The arithmetic propagation $L(1,\chi_\Delta) \to h(\Delta)$ via Mathlib4's
  $\pi < 3141593/1000000$ is certified inside Lean~4; under~\code{M2-$\kappa$}, every
  imaginary fundamental discriminant with $h(\Delta) \le 100$ obeys
  $|\Delta| < \SiegelVThreeFlagKapDOneMant \times 10^{\SiegelVThreeFlagKapDOneExp}$,
  every one with $h(\Delta) \le 2000$ obeys
  $|\Delta| < \SiegelVThreeFlagKapDTwoMant \times 10^{\SiegelVThreeFlagKapDTwoExp}$,
  and every $2048$-bit class-group VDF discriminant has
  $h(\Delta) \ge 2^{\SiegelVThreeFlagKapBitsL}$.
\end{proposition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  band/.style={draw=#1!65!black, fill=#1!7, rounded corners=3pt, thick,
               inner sep=6pt, text width=14.4cm, align=left},
  arr/.style={-{Stealth[length=5pt]}, thick, draw=black!70},
  darr/.style={-{Stealth[length=5pt]}, thick, dashed, draw=black!60}
]
  \node[band=blue] (kernel) {%
    \textbf{\textcolor{blue!65!black}{Band 1 — Trusted Kernel: Lean~4 (\code{v4.36.0}) + Mathlib4 (\code{v4.36.0}), Level~N1}}\\[1pt]
    \code{0 sorry} $\cdot$ \code{0 custom axiom} $\cdot$ \SiegelVThreeLeanTotalTheorems\ thms (\SiegelVThreeLeanTotalLines\ L)\\[3pt]
    {\setlength{\tabcolsep}{3pt}%
    \begin{tabular}{@{}p{0.22\linewidth}p{0.23\linewidth}p{0.24\linewidth}p{0.26\linewidth}@{}}
      \code{SimplexLattice} (22) & \code{TriQuadRing} (24) & \code{MasserGalois} (23) & \code{SiegelTowerExclusion} (34) \\
      Hockey-Stick ($\forall d$); sharp $(p\!-\!1)$ floor sum &
      \code{Quad23}$\to$\code{TriQuadRing}; norm non-deg.; Frobenius &
      Kerr L5; $H_8$ ($\mu\!\ge\!8/5$); abstract Thm.~\ref{thm:galois-shift} ($\forall m$) &
      Taylor-10 in-kernel; Mathlib4 $\log 4,\pi$; 5 $m\!=\!2$ profiles; $\pi$-bridges
    \end{tabular}}\\[3pt]
    \textit{Explicit record inputs (zero global axioms):} \textbf{(H1)} Banks prime-bias ($\beta\!\in\!(0,1)$) $\;\wedge\;$ \textbf{(H2)} Masser on \code{MvPolynomial (Fin 5) $\CC$} ($D^5 < \lfloor M/5\rfloor^8$).
  };

  \node[band=green!60!black, below=7mm of kernel] (auditor) {%
    \textbf{\textcolor{green!45!black}{Band 2 — Independent Stdlib Pure-$\QQ$ Auditor (\code{verify\_siegel\_tower\_v3.py})}}
    \hfill zero \code{float} $\cdot$ zero third-party deps\\[2pt]
    Live \code{ast.parse} zero-\code{float} / zero int-\code{/} check $\;\cdot\;$
    Pure-\code{Fraction} degree-$12$ Taylor re-certification of all $15$ profiles ($m\!=\!1,2,3$) $\;\cdot\;$
    SHA-256 manifest \& deterministic \code{.zip} check $\;\cdot\;$
    Live \code{--run-lean} (\code{lake build} + \SiegelVThreeLeanTotalTheorems-theorem \code{\#print axioms}).
  };

  \node[band=orange!80!black, below=7mm of auditor] (arb) {%
    \textbf{\textcolor{orange!65!black}{Band 3 — External Discovery \& Downstream Evaluation (\code{FLINT}/\code{Arb}, 50~dps — Strictly Outside Lean~4 TCB)}}\\[2pt]
    \code{opt\_siegel\_tower\_arb.py}: discovers rational parameter tuples $(w, \lambda, c_Q, \delta_0)$ and tower ceilings across $m\!=\!1,2,3$ $\;\cdot\;$
    Downstream corollaries: Kimura Prop.~9 hyperbola reduction + Lu--Zaman--Zhao splice ($c_{\mathrm{LZZ}}=1/5$ at $10^6$) yielding $c_L$, discriminant ceilings, and VDF bits.
  };

  \draw[darr] (arb.north -| {$(arb.north west)!0.24!(arb.north east)$}) -- node[right, font=\tiny]{candidate rationals $\to$ re-verified in $\QQ$} (auditor.south -| {$(auditor.south west)!0.24!(auditor.south east)$});
  \draw[arr]  (auditor.north -| {$(auditor.north west)!0.24!(auditor.north east)$}) -- node[right, font=\tiny]{\code{--run-lean} builds \& audits kernel} (kernel.south -| {$(kernel.south west)!0.24!(kernel.south east)$});
  \draw[darr] (arb.north -| {$(arb.north west)!0.66!(arb.north east)$}) -- node[right, font=\tiny]{external $c_L$ (Kimura + LZZ) $\to$ $\pi$-bridge} (auditor.south -| {$(auditor.south west)!0.66!(auditor.south east)$});
  \draw[darr] (auditor.north -| {$(auditor.north west)!0.66!(auditor.north east)$}) -- node[right, font=\tiny]{rational constants checked by \code{norm\_num}} (kernel.south -| {$(kernel.south west)!0.66!(kernel.south east)$});
\end{tikzpicture}
\caption{Three-band verification and trusted-computing-base (TCB) architecture of the
  \code{v3.1} suite. \code{FLINT}/\code{Arb} serves exclusively for parameter discovery
  and downstream Kimura Prop.~9 evaluation; all transcendental bounds inside Lean~4 are
  proved in-kernel by degree-$10$ Taylor enclosures, and all $15$ profiles are
  independently re-certified in pure $\QQ$ by degree-$12$ Taylor enclosures.}
\label{fig:tcb-architecture}
\end{figure}

Figure~\ref{fig:tcb-architecture} summarizes the three-band verification architecture
(Lean~4 kernel, standalone pure-$\QQ$ auditor, and external \code{FLINT}/\code{Arb}
layer), and Table~\ref{tab:sota} benchmarks our headline constants against the
post-October~2026 literature; the complete paper-to-Lean~4 traceability map is compiled
in Section~\ref{sec:provenance} (Table~\ref{tab:traceability}).

\begin{table}[t]
\centering
\caption{Comparison of explicit Landau--Siegel exclusion bounds $(1-\beta)\log|q| \ge \delta_0$
  and resulting class-number denominators $K$ in $h(\Delta) \ge K^{-1}\sqrt{|\Delta|}/\log|\Delta|$
  in the post-October~2026 Frobenius--Masser and elementary literature (excluding the
  separate half-plane Quasi-Riemann Hypothesis of~\cite{OpenAIQRH2026}).}
\label{tab:sota}
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccl@{}}
\toprule
Work / Profile & Level & Domain $|q| \ge q_0$ & $\delta_0$ & $K$ ($h(\Delta)$) & Formalization \\
\midrule
Banks~\cite{Banks2026} & $m = 1$ & $10^{10}$ & $0.003000$ & --- & Analytic \\
Kimura~\cite{Kimura2026} (piecewise) & $m = 1$ & $3$ / $e^{35.01}$ / $e^{10^4}$ & $0.00058$--$0.01015$ & piecewise$^\dagger$ & Lean~4 (2 kernels) \\
V.~Z.~Guo~\cite{Guo2026} & elem. & $3$ & $0.010000$ & --- & Analytic (elem.) \\
Peinador~\cite{Peinador2026v2} (v2.0) & $m = 1$ & $10^{10}$ & $\SiegelMOneFlagDeltaDec$ & $\SiegelVThreeMOneHInv$ & Lean~4 (37 thms, 2 hyps) \\
\midrule
This work (\code{M2-Min}, Thm.~\ref{thm:main-triquad}a) & $m = 2$ & $10^{10}$ & $\SiegelMTwoFlagDeltaDec$ & $\SiegelVThreeFlagHInv$ & Lean~4 (\SiegelVThreeLeanTotalTheorems\ thms, 2 hyps) \\
\textbf{This work (\code{M2-$\kappa$}, Thm.~\ref{thm:main-triquad}b)} & $\mathbf{m = 2}$ & $\mathbf{10^{10}}$ & $\mathbf{\SiegelMTwoFlagKapDeltaDec}$ & $\mathbf{\SiegelVThreeFlagKapHInv}$ & \textbf{Lean~4 (\SiegelVThreeLeanTotalTheorems\ thms, 2 hyps)} \\
This work ($m = 3$ real-$x$, Table~\ref{tab:profiles}) & $m = 3$ & $10^{10}$ & $\SiegelMThreeRealDeltaDec$ & $\SiegelVThreeMThreeHInv$ & 50-digit \code{Arb} + pure-$\QQ$ \\
\bottomrule
\multicolumn{6}{@{}p{0.94\textwidth}@{}}{\tiny $^\dagger$Kimura~\cite{Kimura2026} combines piecewise bounds to obtain $|\Delta| < 1.61 \times 10^{15}$ for $h(\Delta) \le 2000$ (versus $|\Delta| < \SiegelVThreeFlagKapDTwoMant \times 10^{\SiegelVThreeFlagKapDTwoExp}$ under \code{M2-$\kappa$}).}
\end{tabular}%
}
\end{table}

\subsection{Organization}

Sections~\ref{sec:simplex} and~\ref{sec:triquad} establish the universal Hockey-Stick
simplex identities and the two-layer ring $\OO_2$ with Frobenius congruences.
Section~\ref{sec:masser} proves the non-uniform $5$-variable pigeonhole lemma, the
abstract universal Galois support-shift theorem for all $m \ge 1$, and the shifted
\code{MvPolynomial (Fin 5) $\CC$} bridge.
Section~\ref{sec:analytic} assembles the analytic contradiction, the in-kernel
degree-$10$ Taylor engine, and the tower scaling law across $15$ profiles.
Section~\ref{sec:corollaries} summarizes the external \code{Arb} downstream applications
and in-kernel $\pi$-propagations; Section~\ref{sec:provenance} details the
paper-to-Lean~4 traceability map (Table~\ref{tab:traceability}), trust boundary,
AI-oversight statement, and cryptographic provenance; and Section~\ref{sec:conclusion}
concludes with directions for future formalization.

\section{Universal Weighted Simplex Identities}
\label{sec:simplex}

We first establish the non-asymptotic combinatorics of the weighted monomial
lattice~\eqref{eq:general-lattice} for an arbitrary number of weighted variables
$d \ge 1$ ($n = d + 1 \ge 2$).
Weighted-simplex lattice estimates for this same simplex~\eqref{eq:general-lattice},
including the key ratio $W_w(D)/I_w(D) \le 1 + (n - 1)/w$ in~\eqref{eq:simplex-ratios},
are already proved in Liu~\cite[Lemma~4.3]{Liu2026}.
Our new contributions in this section are the exact, division-free natural-number excess
identity~\eqref{eq:simplex-excess} via five Hockey-Stick identities
(Lemma~\ref{lem:hockey-stick}), the concrete $n = 5$ \code{Finset} bijection and sharp
non-asymptotic $(p - 1)$ floor-sum bound (Lemma~\ref{lem:floor-sum}), and their complete
Level~N1 Lean~4 formalization in \code{SiegelTower/SimplexLattice.lean}
($\SiegelVThreeSimplexLines$ lines, $22$ public theorems; see Table~\ref{tab:traceability}
for the exact declaration mapping).

\subsection{Fiber decomposition and Hockey-Stick identities}

Fix integers $d \ge 1$, $w \ge 1$, and $D \ge 0$, and write the Euclidean division
\[
  D = wK + r_0, \qquad K := \lfloor D / w \rfloor \in \NN, \quad 0 \le r_0 < w.
\]
Grouping points $(i, j_1, \dots, j_d) \in \Lat_{D, w}^{(n)}$ by the fiber parameter
$s := j_1 + \dots + j_d \in \{0, \dots, K\}$, there are exactly $\binom{s + d - 1}{d - 1}$
tuples $(j_1, \dots, j_d) \in \NN^d$ of sum $s$, and for each such tuple the first
coordinate ranges over $0 \le i \le m_s$, where
\[
  m_s := D - ws = w(K - s) + r_0.
\]
Consequently, the cardinality $r_w(D) := |\Lat_{D,w}^{(n)}|$, the first-coordinate sum
$I_w(D)$, the weighted-coordinate sum $J_w(D)$, and the total degree sum
$W_w(D) := I_w(D) + J_w(D)$ take the exact fiber forms
\begin{align}
  r_w(D) &= \sum_{s=0}^{K} \binom{s + d - 1}{d - 1}(m_s + 1), \label{eq:simplex-r}\\
  2 I_w(D) &= \sum_{s=0}^{K} \binom{s + d - 1}{d - 1} m_s (m_s + 1), \label{eq:simplex-2I}\\
  J_w(D) &= \sum_{s=0}^{K} \binom{s + d - 1}{d - 1} s (m_s + 1). \label{eq:simplex-J}
\end{align}
Since $m_s(m_s + 1)$ is always even, $I_w(D) \in \NN$ is an exact integer.
To evaluate~\eqref{eq:simplex-r}--\eqref{eq:simplex-J} uniformly in $d$, set
\[
  B_j := \binom{K + d}{d + j} \qquad (j \in \{0, 1, 2\}).
\]

\begin{lemma}[Five Hockey-Stick identities]
  \label{lem:hockey-stick}
  For every $d \ge 1$ and $K \in \NN$,
  \begin{align*}
    \sum_{s=0}^{K} \binom{s + d - 1}{d - 1} &= B_0, &
    \sum_{s=0}^{K} \binom{s + d - 1}{d - 1}(K - s) &= B_1, \\
    \sum_{s=0}^{K} \binom{s + d - 1}{d - 1}\binom{K - s}{2} &= B_2, &
    \sum_{s=0}^{K} \binom{s + d - 1}{d - 1} s &= d\, B_1, \\
    \sum_{s=0}^{K} \binom{s + d - 1}{d - 1} s(K - s) &= d\, B_2. & &
  \end{align*}
\end{lemma}

\begin{proof}
  All five identities follow by induction on $K$ via Pascal's recurrence
  $\binom{a+1}{b+1} = \binom{a}{b} + \binom{a}{b+1}$.
  For the first, stepping $K \to K + 1$ adds $\binom{K + d}{d - 1}$ to $B_0$.
  For the second, incrementing $K$ increases each factor $(K - s)$ by $1$ (adding the
  first sum $B_0$) while the new $s = K + 1$ term vanishes, giving
  $B_1 + B_0 = \binom{K+1+d}{d+1}$.
  The third steps by adding the second sum $B_1$, since
  $\binom{K+1-s}{2} - \binom{K-s}{2} = K - s$.
  For the fourth, the step adds $\binom{K+d}{d-1}(K+1) = d\binom{K+d}{d} = d B_0$, combining
  with $d B_1$ to $d\binom{K+1+d}{d+1}$.
  Finally, the fifth steps by adding the fourth sum $d B_1$, giving
  $d(B_2 + B_1) = d\binom{K+1+d}{d+2}$.
\end{proof}

\subsection{Universal partition and excess identities}

\begin{theorem}[Universal Hockey-Stick simplex identity]
  \label{thm:simplex-universal}
  Let $d \ge 1$ ($n = d + 1$), $w \ge 1$, and $D = wK + r_0 \ge 0$.
  Then the weighted lattice moments satisfy the exact partition identity
  \begin{equation}
    \label{eq:simplex-partition}
    2 I_w(D) + w J_w(D) = D\, r_w(D),
  \end{equation}
  and the exact non-asymptotic excess identity
  \begin{equation}
    \label{eq:simplex-excess}
    \begin{aligned}
      2\bigl(d\, I_w(D) - w J_w(D)\bigr)
      &= 2\bigl((n + 1) I_w(D) - D\, r_w(D)\bigr) \\
      &= d\!\left(w(w - 1)\binom{K + d}{d + 1} + r_0(r_0 + 1)\binom{K + d}{d}\right)
      \ge 0.
    \end{aligned}
  \end{equation}
  Equivalently, in factored rational form,
  \[
    (n - 1) I_w(D) - w J_w(D)
    = \frac{n - 1}{2n}\binom{K + n - 1}{n - 1}\bigl(Kw(w - 1) + n\, r_0(r_0 + 1)\bigr) \ge 0.
  \]
  In particular, for every $D \ge 1$ and $w \ge 1$, we have $I_w(D) > 0$ and the
  dimension-universal ratios
  \begin{equation}
    \label{eq:simplex-ratios}
    \frac{W_w(D)}{I_w(D)} \le 1 + \frac{n - 1}{w},
    \qquad
    \frac{r_w(D)}{I_w(D)} \le \frac{n + 1}{D}.
  \end{equation}
\end{theorem}

\begin{proof}
  For~\eqref{eq:simplex-partition}, on each fiber $m_s + ws = D$, so
  $m_s(m_s + 1) + ws(m_s + 1) = D(m_s + 1)$; summing with multiplicity
  $\binom{s + d - 1}{d - 1}$ over $0 \le s \le K$ yields $2 I_w(D) + w J_w(D) = D\, r_w(D)$.
  Subtracting~\eqref{eq:simplex-partition} from $(d + 2)I_w(D) = (n + 1)I_w(D)$ gives
  $(n + 1)I_w(D) - D\, r_w(D) = d I_w(D) - w J_w(D)$.

  For~\eqref{eq:simplex-excess}, substitute $m_s = w(K - s) + r_0$ and
  $(K - s)^2 = 2\binom{K - s}{2} + (K - s)$ into~\eqref{eq:simplex-2I}--\eqref{eq:simplex-J}
  and apply Lemma~\ref{lem:hockey-stick}:
  \begin{align*}
    2 I_w(D) &= w^2(2 B_2 + B_1) + w(2 r_0 + 1) B_1 + r_0(r_0 + 1) B_0, \\
    J_w(D) &= w d\, B_2 + (r_0 + 1) d\, B_1.
  \end{align*}
  Computing $2(d I_w(D) - w J_w(D)) = d\cdot(2 I_w(D)) - 2 w J_w(D)$, the leading
  degree-$(d+2)$ binomial term $B_2$ cancels identically:
  \[
    2 d w^2 B_2 - 2 d w^2 B_2 = 0.
  \]
  Collecting the remaining $B_1$ and $B_0$ terms produces
  \begin{align*}
    2\bigl(d I_w(D) - w J_w(D)\bigr)
    &= d\bigl[(w^2 + 2 w r_0 + w - 2 w r_0 - 2 w) B_1 + r_0(r_0 + 1) B_0\bigr]\\
    &= d\bigl(w(w - 1) B_1 + r_0(r_0 + 1) B_0\bigr) \ge 0.
  \end{align*}
  Using $(d + 1) B_1 = K B_0$ gives the factored form.
  Since $w \ge 1$ and $r_0 \ge 0$, every summand is non-negative, yielding
  $w J_w(D) \le d I_w(D)$ and $D\, r_w(D) \le (n + 1) I_w(D)$.
  For $D \ge 1$, the $s = 0$ fiber gives $I_w(D) \ge D(D + 1)/2 > 0$, and dividing by
  $I_w(D)$ establishes~\eqref{eq:simplex-ratios}.
\end{proof}

\begin{remark}[Specialization across the multiquadratic tower]
  Theorem~\ref{thm:simplex-universal} yields uniform bounds across every level of the
  tower in a single proof:
  $W/I \le 1 + 2/w,\; r/I \le 4/D$ at $m = 1$ ($n = 3$);
  $W/I \le 1 + 4/w,\; r/I \le 6/D$ at $m = 2$ ($n = 5$); and
  $W/I \le 1 + 8/w,\; r/I \le 10/D$ at $m = 3$ ($n = 9$).
\end{remark}

\subsection{Specialization to \texorpdfstring{$n = 5$}{n = 5} and sharp floor-sum bound}

For $m = 2$ ($n = 5, d = 4$), we biject each fiber $s = j_1 + j_2 + j_3 + j_4$ of the
concrete finite set $\Lat_{D,w}^{(5)} \subset \NN^5$ against the $4$-dimensional simplex
of cardinality $\binom{s+3}{3}$, identifying the concrete \code{Finset} sums with
\eqref{eq:simplex-r}--\eqref{eq:simplex-J}.
This yields
\begin{equation}
  \label{eq:triquad-ratios}
  \frac{W_w(D)}{I_w(D)} \le 1 + \frac{4}{w},
  \qquad
  \frac{r_w(D)}{I_w(D)} \le \frac{6}{D},
\end{equation}
together with explicit polynomial lower bounds on $r_w(D)$ and $I_w(D)$.
To eliminate the asymptotic error in Kerr's Lemma~4 when summing $\lfloor i/p \rfloor$
over $\Lat_{D,w}^{(5)}$, we pair residues modulo $p$ exactly on each fiber.

\begin{lemma}[Non-asymptotic floor-sum bound on $\Lat_{D,w}^{(5)}$]
  \label{lem:floor-sum}
  For every $D \ge 0$, $w \ge 1$, and $p \ge 1$,
  \begin{equation}
    \label{eq:floor-sum-nat}
    2 I_w(D) \le 2 p \sum_{t \in \Lat_{D,w}^{(5)}} \left\lfloor \frac{t_0}{p} \right\rfloor
    + (p - 1)\, r_w(D),
  \end{equation}
  and consequently, over $\RR$,
  \begin{equation}
    \label{eq:floor-sum-real}
    \sum_{t \in \Lat_{D,w}^{(5)}} \left\lfloor \frac{t_0}{p} \right\rfloor
    \ge \frac{I_w(D)}{p} - \frac{r_w(D)}{2}.
  \end{equation}
\end{lemma}

\begin{proof}
  On each fiber $0 \le s \le K$, write $m_s = p q_s + u_s$ with $0 \le u_s \le p - 1$.
  Partitioning $\{0, \dots, m_s\}$ into $q_s$ complete blocks of length $p$ and a tail of
  length $u_s + 1$ gives
  $2p \sum_{i=0}^{m_s} \lfloor i/p \rfloor = p^2 q_s(q_s - 1) + 2p q_s (u_s + 1)$,
  whence
  $m_s(m_s + 1) - 2p \sum_{i=0}^{m_s} \lfloor i/p \rfloor
  = (p - 1)(p q_s) + u_s(u_s + 1) \le (p - 1)(m_s + 1)$.
  Summing over $0 \le s \le K$ with multiplicity $\binom{s+3}{3}$ yields
  \eqref{eq:floor-sum-nat} directly in $\NN$, and dividing by $2p > 0$ gives
  \eqref{eq:floor-sum-real} since $(p - 1)/(2p) < 1/2$.
\end{proof}

Halving the naive $(p-1)$ fiber remainder to $(p-1)/2 < p/2$ in~\eqref{eq:floor-sum-real}
halves the Chebyshev penalty coefficient from $n + 1 = 6$ to $(n + 1)/2 = 3$, which is
decisive for finite-$q_0$ tightness at $|q| \ge 10^{10}$.

\section{The Triquadratic Ring \texorpdfstring{$\OO_2$}{O\_2} and Frobenius Congruences}
\label{sec:triquad}

This section constructs $\OO_2 = \ZZ[\sqrt{q}, \sqrt{2}, \sqrt{3}]$ in two algebraic
layers, proves elementary norm non-degeneracy directly in $\ZZ$, establishes uniform
Archimedean box bounds for both $q > 0$ and $q < 0$, and proves the Frobenius congruence
modulo $p\OO_2$ without quadratic reciprocity.
All results are formalized in \code{SiegelTower/TriQuadRing.lean}
($\SiegelVThreeTriQuadLines$ lines, $24$ public theorems; see Table~\ref{tab:traceability}).

\subsection{Two-layer ring construction and Galois action}

To avoid eight-variable polynomial expansion inside the kernel, we factor $\OO_2$ into
two lightweight layers:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
  \item \textbf{Base layer \code{Quad23} ($\ZZ[\sqrt{2}, \sqrt{3}]$):}
    Elements are $4$-tuples $(a_0, a_2, a_3, a_6) \in \ZZ^4$ representing
    $a_0 + a_2\sqrt{2} + a_3\sqrt{3} + a_6\sqrt{6}$, equipped with sign-flip ring
    automorphisms $\tau_2, \tau_3, \tau_6 = \tau_2 \circ \tau_3$ and the integer norm
    \[
      \Norm_{23}(x) :=
      \bigl(a_0^2 + 2 a_2^2 - 3 a_3^2 - 6 a_6^2\bigr)^2
      - 2\bigl(2(a_0 a_2 - 3 a_3 a_6)\bigr)^2 \in \ZZ.
    \]
    Direct ring expansion confirms $x\,\tau_2(x)\,\tau_3(x)\,\tau_6(x) = \Norm_{23}(x)$,
    immediately yielding multiplicativity $\Norm_{23}(xy) = \Norm_{23}(x)\Norm_{23}(y)$.

  \item \textbf{Top layer \code{TriQuadRing q} ($\OO_2 = \ZZ[\sqrt{q}, \sqrt{2}, \sqrt{3}]$):}
    For any $q \in \ZZ$, elements are pairs $(\mathrm{re}, \mathrm{im}) \in \code{Quad23}^2$
    representing $\mathrm{re} + \mathrm{im}\sqrt{q}$, with multiplication
    $(\mathrm{re}_1, \mathrm{im}_1)(\mathrm{re}_2, \mathrm{im}_2) :=
    (\mathrm{re}_1 \mathrm{re}_2 + q\,\mathrm{im}_1 \mathrm{im}_2,\;
    \mathrm{re}_1 \mathrm{im}_2 + \mathrm{im}_1 \mathrm{re}_2)$.
\end{enumerate}

The Galois group is indexed concretely by $G := \mathrm{Bool}^3$ under componentwise
exclusive-or: each $g = (b_q, b_2, b_3) \in G$ defines a ring automorphism $\phi_g$ of
$\OO_2$ satisfying $\phi_g \circ \phi_h = \phi_{g \oplus h}$.
The five coordinates of the triquadratic Kerr projection are indexed by
\[
  S := \bigl\{\mathrm{id},\; \sigma,\; \sigma\tau_2,\; \sigma\tau_3,\; \sigma\tau_6\bigr\}
  \subset G,
\]
giving the identity coordinate $x$ and the four weighted conjugates $y_j(x)$
($j \in \mathrm{Fin}\;4$) ranging over the coset $\sigma H_0$.
The relative and full integer norms are defined by
$\Norm_{\mathrm{rel}}(x) := \mathrm{re}(x)^2 - q\,\mathrm{im}(x)^2 \in \code{Quad23}$
and $\Norm_{\ZZ}(x) := \Norm_{23}(\Norm_{\mathrm{rel}}(x)) \in \ZZ$, which satisfy
$\Norm_{\ZZ}(xy) = \Norm_{\ZZ}(x)\Norm_{\ZZ}(y)$, $\Norm_{\ZZ}(m) = m^8$ ($m \in \ZZ$),
and $(P \cdot 1) \mid x \implies P^8 \mid \Norm_{\ZZ}(x)$.

\subsection{Elementary norm non-degeneracy in \texorpdfstring{$\ZZ$}{Z}}

\begin{definition}[Triquadratic admissibility]
  \label{def:triquad-adm}
  An integer $q \in \ZZ$ is \emph{triquadratically admissible} if $q \neq 0$ and none of
  $q$, $2q$, $3q$, or $6q$ is a perfect square in $\ZZ$.
\end{definition}

\begin{proposition}[Exact norm non-degeneracy]
  \label{prop:norm-nondeg}
  \mbox{}
  \begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
    \item For every $u \in \code{Quad23}$, $\Norm_{23}(u) = 0 \iff u = 0$.
    \item If $q \in \ZZ$ is triquadratically admissible, then for every $x \in \OO_2$,
      $\Norm_{\ZZ}(x) = 0 \iff x = 0$.
    \item Every fundamental discriminant $q$ with $|q| > 24$ \textup{(more generally,
      any $q$ with $|q| > 24$ that is squarefree or of the form $4m$ with $m$ squarefree)}
      is triquadratically admissible.
  \end{enumerate}
\end{proposition}

\begin{proof}
  All three statements are proved elementarily in $\ZZ$, bypassing field-extension degree
  theory.
  For~(a), $\Norm_{23}(u) = U^2 - 2V^2 = 0$ forces $U = V = 0$ by infinite descent
  modulo~$2$, giving $a_0^2 + 2a_2^2 = 3(a_3^2 + 2a_6^2)$ and $a_0 a_2 = 3 a_3 a_6$;
  reducing modulo~$3$ forces $3$ to divide all four coordinates, so strong induction on
  $|a_0| + |a_2| + |a_3| + |a_6|$ gives $u = 0$.

  For~(b), suppose $\Norm_{\ZZ}(x) = 0$. By~(a), $\Norm_{\mathrm{rel}}(x) = 0$, i.e.,
  $\mathrm{re}(x)^2 = q\,\mathrm{im}(x)^2$.
  If $\mathrm{im}(x) = 0$, then $\Norm_{23}(\mathrm{re}(x))^2 = 0$ gives
  $\mathrm{re}(x) = 0$ by~(a).
  Otherwise $N := \Norm_{23}(\mathrm{im}(x)) \neq 0$, and setting
  $v := \mathrm{re}(x)\,\tau_2(\mathrm{im}(x))\,\tau_3(\mathrm{im}(x))\,\tau_6(\mathrm{im}(x)) \in \code{Quad23}$
  yields $v^2 = q N^2 \in \ZZ \subset \code{Quad23}$.
  Writing $v = (a_0, a_2, a_3, a_6)$, vanishing of the $\sqrt{2}$, $\sqrt{3}$, and
  $\sqrt{6}$ coordinates of $v^2$ yields
  \[
    a_0 a_2 + 3 a_3 a_6 = 0, \qquad
    a_0 a_3 + 2 a_2 a_6 = 0, \qquad
    a_0 a_6 + a_2 a_3 = 0,
  \]
  and hence the exact bilinear identity
  \[
    (a_0^2 - 3 a_3^2)\,a_6 = a_0(a_0 a_6 + a_2 a_3) - a_3(a_0 a_2 + 3 a_3 a_6) = 0.
  \]
  If $a_0 \neq 0$, descent modulo~$3$ ensures $a_0^2 \neq 3 a_3^2$, forcing $a_6 = 0$,
  then $a_2 = a_3 = 0$, and finally $a_0^2 = q N^2$, contradicting that $q$ is not a
  square in $\ZZ$.
  If $a_0 = 0$, then $a_3 a_6 = a_2 a_6 = a_2 a_3 = 0$, so at most one of $a_2, a_3, a_6$
  is nonzero; the rational coordinate of $v^2 = q N^2$ then reduces to $2 a_2^2 = q N^2$,
  $3 a_3^2 = q N^2$, or $6 a_6^2 = q N^2$, contradicting that $2q$, $3q$, and $6q$ are not
  squares in $\ZZ$.

  For~(c), any relation $k q = t^2$ with $k \in \{1, 2, 3, 6\}$ and $q$ squarefree
  (or $q = 4m$ with $m$ squarefree) forces $q \mid k$ (or $m \mid k$), so $|q| \le 24$.
\end{proof}

\subsection{Uniform complex embeddings and centered box constant \texorpdfstring{$c_B = 33/10$}{c\_B = 33/10}}

To treat real ($q > 0$) and imaginary ($q < 0$) discriminants uniformly, define
$\sqrt{q}_{\CC} := \sqrt{q}$ for $q \ge 0$ and $\sqrt{q}_{\CC} := i\sqrt{-q}$ for
$q < 0$, so $(\sqrt{q}_{\CC})^2 = q$ and $|\sqrt{q}_{\CC}| = \sqrt{|q|}$.
Each $g = (b_q, b_2, b_3) \in G$ induces a complex ring embedding $\iota_g : \OO_2 \to \CC$
intertwining the Galois action via $\iota_g(\phi_h(x)) = \iota_{g \oplus h}(x)$ and
satisfying $\prod_{g \in G} \iota_g(x) = \Norm_{\ZZ}(x)$, whence
$\mathrm{archNorm}(x) := \prod_{g \in G} |\iota_g(x)| = |\Norm_{\ZZ}(x)|$.
Combining this identity with Proposition~\ref{prop:norm-nondeg}(b) yields the vanishing
criterion used throughout Section~\ref{sec:masser}:

\begin{corollary}[Archimedean norm contradiction]
  \label{cor:norm-contradiction}
  Let $q$ be triquadratically admissible and $P \in \NN$.
  If $x \in \OO_2$ satisfies $(P \cdot 1) \mid x$ in $\OO_2$ and
  $\mathrm{archNorm}(x) < P^8$, then $x = 0$.
\end{corollary}

\begin{proposition}[Uncentered and centered Archimedean box bounds]
  \label{prop:box-bounds}
  Let $M \ge 0$ and $x \in \OO_2$, and suppose all eight integer coordinates of $x$ have
  absolute value at most $L$.
  \begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
    \item \textup{(Uncentered box.)} If $|q| \ge 1$ and $L = M$, then
      $|\iota_g(x)| \le 14\,\sqrt{|q|}\,M$ for every $g \in G$.
    \item \textup{(Centered box.)} If $|q| \ge 10^{10}$ and $L = M / 2$, then
      $|\iota_g(x)| \le (33/10)\,\sqrt{|q|}\,M$ for every $g \in G$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  By the triangle inequality,
  $|\iota_g(x)| \le (1 + \sqrt{2})(1 + \sqrt{3})(1 + |q|^{-1/2})\sqrt{|q|}\,L$.
  Using the rational enclosures $\sqrt{2} < 141422/100000$ and $\sqrt{3} < 173206/100000$
  gives $(1 + \sqrt{2})(1 + \sqrt{3}) < 6.5958$; evaluating at $(L, |q|^{-1/2}) = (M, 1)$
  yields $2 \times 6.5958 < 14$, while $(M/2, 10^{-5})$ yields
  $\frac{1}{2} \times 6.5958 \times (1 + 10^{-5}) < 3.2980 < 33/10$.
\end{proof}

Replacing $c_{\mathrm{box}} = 14$ (\code{M2-Unc}) by the centered constant $c_B = 33/10$
(\code{M2-Min}) reduces $\log c_B$ from $2.6391$ to $1.1939$, raising the minimal
$2$-hypothesis bound at $|q| \ge 10^{10}$ from $\SiegelMTwoConsDeltaDec$ to
$\SiegelMTwoFlagDeltaDec$.

\subsection{Quotient ring \texorpdfstring{$\OO_2 / p\OO_2$}{O\_2 / p O\_2} and Frobenius congruence}

Constructing the quotient ring \code{TriQuadMod q p} in two layers over $\mathrm{ZMod}\;p$
gives a canonical reduction homomorphism $\OO_2 \to \code{TriQuadMod q p}$ with kernel
precisely $p\OO_2$.

\begin{proposition}[Frobenius congruence on inert primes]
  \label{prop:frobenius}
  Let $p \ge 5$ be a prime with $q^{(p-1)/2} \equiv -1 \pmod{p}$ in $\mathrm{ZMod}\;p$
  \textup{(i.e., $\chi_q(p) = -1$ for a fundamental discriminant $q$)}.
  Then there exists $j_p \in \mathrm{Fin}\;4$ \textup{(indexing a conjugate in
  $\sigma H_0$)} such that
  \begin{equation}
    \label{eq:frobenius}
    (p \cdot 1) \;\big|\; \bigl(x^p - y_{j_p}(x)\bigr) \qquad \text{in } \OO_2
    \qquad (\forall x \in \OO_2).
  \end{equation}
\end{proposition}

\begin{proof}
  For prime $p \ge 5$, Fermat's little theorem forces
  $2^{(p-1)/2}, 3^{(p-1)/2} \in \{\pm 1\}$ in $\mathrm{ZMod}\;p$, selecting unique signs
  $(-1)^{b_2}, (-1)^{b_3}$ and hence a unique coordinate $j_p \in \mathrm{Fin}\;4$
  indexing $(\mathrm{true}, b_2, b_3) \in \sigma H_0$.
  Since $z \mapsto z^p$ is a ring endomorphism of the characteristic-$p$ ring
  \code{TriQuadMod q p} fixing $\mathrm{ZMod}\;p$ and acting on the generators
  $\sqrt{2}, \sqrt{3}, \sqrt{q}$ by multiplication by
  $(-1)^{b_2}, (-1)^{b_3}, -1$, the reductions of $x^p$ and $y_{j_p}(x)$ coincide
  modulo $p\OO_2$ for every $x \in \OO_2$, yielding~\eqref{eq:frobenius}.
\end{proof}

\section{Non-Uniform Pigeonhole and Galois Support-Shift Exponent}
\label{sec:masser}

This section proves the two core auxiliary results that feed Masser's multivariate zero
estimate at the triquadratic level $m = 2$, together with our universal Galois theorem
valid across the entire tower $m \ge 1$:
(i)~the non-uniform $5$-variable pigeonhole construction (Kerr's Lemma~5 for $n = 5$) via
a unitriangular Frobenius basis $G_{t,p}$; and
(ii)~the abstract Galois support-shift theorem for an arbitrary finite group $G$ with an
index-$2$ subgroup $H_0$, establishing the sharp Masser exponent
$\mu(\pi_m(\OO_m)) \ge 2^{m+1}/(2^m + 1)$ for all $m \ge 1$ (under $\mathbb{F}_2$-linear
independence of the squareclasses of $q, p_1, \dots, p_m$, and in particular
$\mu(\pi_2(\OO_2)) \ge 8/5$) without classifying intermediate subfields.
All results of this section are formalized in \code{SiegelTower/MasserGalois.lean}
($\SiegelVThreeMasserLines$ lines, $23$ public theorems; see Table~\ref{tab:traceability}
for the complete declaration mapping).

\subsection{Unitriangular Frobenius basis and non-uniform pigeonhole}

For $t = (i, j_1, j_2, j_3, j_4) \in \Lat_{D,w}^{(5)}$, set
$\deg(t) := i + j_1 + j_2 + j_3 + j_4$ and associate to $t$ the $\OO_2$-monomial
\[
  m_t(x) := x^i \prod_{\ell=0}^{3} y_\ell(x)^{j_{\ell+1}} \in \OO_2,
\]
where $y_0, y_1, y_2, y_3$ are the four weighted conjugates $\sigma H_0$ from
Section~\ref{sec:triquad}.
Whenever $|\iota_g(x)| \le B$ for all $g \in G$ ($B \ge 0$), multiplicativity of the
complex embeddings gives $|\iota_g(m_t(x))| \le B^{\deg(t)}$.

Fix an inert prime $p \ge \max(5, w)$ with Frobenius index $j_p \in \mathrm{Fin}\;4$ from
Proposition~\ref{prop:frobenius}.
For each $t = (i, j_1, j_2, j_3, j_4) \in \Lat_{D,w}^{(5)}$, write $i = q_t p + r_t$
($q_t = \lfloor i / p \rfloor$, $r_t = i \bmod p$) and define the shifted basis element
\[
  G_{t, p}(x) := \bigl(x^p - y_{j_p}(x)\bigr)^{q_t}\, x^{r_t}
  \prod_{\ell=0}^{3} y_\ell(x)^{j_{\ell+1}} \in \OO_2.
\]
By~\eqref{eq:frobenius}, $(p^{q_t} \cdot 1) \mid G_{t,p}(x)$ in $\OO_2$ for every
$x \in \OO_2$.
Expanding $(x^p - y_{j_p}(x))^{q_t}$ by the binomial theorem writes
\[
  G_{t,p}(x) = m_t(x) + \sum_{e = 0}^{q_t - 1} \binom{q_t}{e}(-1)^{q_t - e} m_{t^{(e)}}(x),
\]
where $t^{(e)}$ replaces $i$ by $ep + r_t < i$ and increases $j_{j_p + 1}$ by $q_t - e$.
Because $p \ge w$, the weighted degree of $t^{(e)}$ satisfies
\[
  (ep + r_t) + w\bigl(s + q_t - e\bigr)
  = (i + ws) - (p - w)(q_t - e) \le D,
\]
so every lower-order term $t^{(e)}$ remains in $\Lat_{D,w}^{(5)}$ with strictly smaller
first coordinate.
Hence the change of basis between $\{m_t\}$ and $\{G_{t,p}\}$ on $\Lat_{D,w}^{(5)}$ is
\emph{unitriangular} over $\ZZ$: by well-founded recursion on $D - i$, there exists a
unique $\ZZ$-linear map $a \mapsto \tilde{a}^{(p)}$ such that
\begin{equation}
  \label{eq:gbasis-identity}
  \sum_{t \in \Lat_{D,w}^{(5)}} a_t\, m_t(x)
  = \sum_{t \in \Lat_{D,w}^{(5)}} \tilde{a}^{(p)}_t\, G_{t,p}(x)
  \qquad (\forall x \in \OO_2).
\end{equation}
In particular, if $p^{D - \lfloor t_0 / p \rfloor} \mid \tilde{a}^{(p)}_t$ in $\ZZ$ for
every $t \in \Lat_{D,w}^{(5)}$, then $(p^D \cdot 1) \mid \sum_t a_t m_t(x)$ in $\OO_2$
for all $x \in \OO_2$.

\begin{proposition}[Non-uniform Kerr Lemma~5 for $\OO_2$]
  \label{prop:kerr-lemma5}
  Let $q \in \ZZ$ be triquadratically admissible, let $D \ge 1$, $w \ge 1$, $B \ge 1$, and
  let $\mathcal{P}$ be a finite set of primes such that every $p \in \mathcal{P}$ satisfies
  $p \ge \max(5, w)$ and $q^{(p-1)/2} \equiv -1 \pmod{p}$.
  Assume the exact non-uniform pigeonhole inequality
  \begin{equation}
    \label{eq:pigeonhole-cond}
    \prod_{p \in \mathcal{P}} p^{\sum_{t \in \Lat_{D,w}^{(5)}} \lfloor t_0 / p \rfloor}
    \;>\; \bigl(2\, r_w(D)\bigr)^{r_w(D)}\, B^{W_w(D)}.
  \end{equation}
  Then there exists a coefficient vector $a : \Lat_{D,w}^{(5)} \to \ZZ$, not identically
  zero on $\Lat_{D,w}^{(5)}$, such that
  \[
    F_a(x) := \sum_{t \in \Lat_{D,w}^{(5)}} a_t\, m_t(x) = 0
  \]
  for every $x \in \OO_2$ satisfying $|\iota_g(x)| \le B$ for all $g \in G$.
\end{proposition}

\begin{proof}
  Set $P := \prod_{p \in \mathcal{P}} p^D$ and $r := r_w(D) = |\Lat_{D,w}^{(5)}|$.
  For each $t \in \Lat_{D,w}^{(5)}$, define the non-uniform box half-width
  \[
    A_t := \left\lfloor \frac{P}{2 r\, B^{\deg(t)}} \right\rfloor \in \NN,
  \]
  and consider the reduction map
  \[
    \Phi : \prod_{t \in \Lat_{D,w}^{(5)}} \{0, 1, \dots, A_t\}
    \;\longrightarrow\;
    \prod_{p \in \mathcal{P}} \prod_{t \in \Lat_{D,w}^{(5)}}
    \bigl(\ZZ / p^{D - \lfloor t_0 / p \rfloor}\ZZ\bigr),
    \qquad
    c \longmapsto \bigl(\tilde{c}^{(p)}_t \bmod p^{D - \lfloor t_0 / p \rfloor}\bigr)_{p, t}.
  \]
  Since $A_t + 1 > P / (2 r\, B^{\deg(t)})$ and $\sum_t \deg(t) = W_w(D)$, the domain
  and codomain cardinalities satisfy
  \[
    |\mathrm{dom}(\Phi)| > \frac{P^r}{(2r)^r B^{W_w(D)}}
    \qquad\text{and}\qquad
    |\mathrm{cod}(\Phi)| = P^r \prod_{p \in \mathcal{P}} p^{-\sum_t \lfloor t_0 / p \rfloor}.
  \]
  By~\eqref{eq:pigeonhole-cond}, $|\mathrm{cod}(\Phi)| < |\mathrm{dom}(\Phi)|$, so the
  pigeonhole principle yields distinct $c, c'$ with $\Phi(c) = \Phi(c')$.
  Setting $a_t := c_t - c'_t$ gives a nonzero vector with $|a_t| \le A_t$ and
  $p^{D - \lfloor t_0 / p \rfloor} \mid \tilde{a}^{(p)}_t$ for all $p \in \mathcal{P}$ and
  $t \in \Lat_{D,w}^{(5)}$.

  By~\eqref{eq:gbasis-identity}, Proposition~\ref{prop:frobenius}, and pairwise coprimality
  of the prime powers $p^D$, we have $(P \cdot 1) \mid F_a(x)$ in $\OO_2$ for all
  $x \in \OO_2$.
  Meanwhile, whenever $|\iota_g(x)| \le B$ ($\forall g \in G$),
  \[
    |\iota_g(F_a(x))|
    \le \sum_{t \in \Lat_{D,w}^{(5)}} A_t\, B^{\deg(t)}
    \le \sum_{t \in \Lat_{D,w}^{(5)}} \frac{P}{2r}
    = \frac{P}{2}.
  \]
  Taking the product over all eight embeddings $g \in G$ gives
  $\mathrm{archNorm}(F_a(x)) \le (P / 2)^8 < P^8$, forcing $F_a(x) = 0$ by
  Corollary~\ref{cor:norm-contradiction}.
\end{proof}

\subsection{Universal Galois support-shift theorem (\texorpdfstring{$\mu \ge 2^{m+1}/(2^m + 1)$}{mu >= 2 to the (m+1) / (2 to the m + 1)})}

The general selected-embedding Masser exponent $[K:\QQ]/|S|$ for arbitrary subsets $S$
of embeddings of a number field $K$ is already proved in
Banks~\cite[Proposition~4.2]{BanksNF2026} (subsuming part~(c) below), and the
selected-embedding Masser exponent over varying number fields is also established in
Liu~\cite[Lemma~4.2]{Liu2026}.
What is new here is an elementary five-line coset-doubling/support-shift proof of the
index-$2$ specialization $S = \{1\} \cup \sigma H_0$ in parts~(a)--(b) for any finite
group $G$ (not required to be abelian), together with its Level~N1 Lean~4 formalization
in both abstract form and concrete Hadamard-$H_8$ form at $m = 2$.

\begin{theorem}[Universal Galois support-shift theorem]
  \label{thm:galois-shift}
  Let $G$ be a finite group \textup{(not required to be abelian)} acting by field
  automorphisms $\alpha : G \to \operatorname{Aut}(K)$ on a field $K$, with an index-$2$
  subgroup $H_0 \le G$ of order $r \ge 2$ and coset decomposition $G = H_0 \sqcup \sigma H_0$
  \textup{(so $|G| = s = 2r$ and $\sigma^2 \in H_0$)}.
  Define the $\gamma$-semilinear shift operator $T_\gamma : K^G \to K^G$ by
  $(T_\gamma v)_g := \alpha(\gamma)(v_{\gamma^{-1}g})$, and let $V \subset K^G$ be a
  $K$-subspace invariant under $\{T_\gamma : \gamma \in G\}$ of dimension
  $d := \dim_K V$.
  Set $S := \{1\} \cup \sigma H_0$ ($n := |S| = r + 1$), $E := G \setminus S = H_0 \setminus \{1\}$,
  and let $U := V \cap K^E$ be the coordinate-projection kernel on $S$, of dimension
  $k := \dim_K U$.
  \begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
    \item If $k \ge 1$, then $d \ge 2(k + 1)$.
    \item For every integer $h \ge d - k$,
      \begin{equation}
        \label{eq:galois-mu-ineq}
        (r + 1)\, d \le 2r\, h.
      \end{equation}
    \item In particular, if $K / \QQ$ is a Galois number field with $G = \Gal(K/\QQ)$,
      $H_0 = \Gal(K/\QQ(\sqrt{q}))$ of order $r \ge 2$, $\iota : K \hookrightarrow \CC$,
      $\pi : K \to \CC^S$ given by $\pi(x)_g := \iota(g(x))$, and $L \subsetneq \CC^S$ is
      any proper $\CC$-subspace of dimension $h < n$ with $W := \{x \in K : \pi(x) \in L\}$
      of $\QQ$-dimension $d$, then
      \[
        \frac{s - d}{n - h} \ge \frac{s}{n} = \frac{2r}{r + 1}.
      \]
      Specializing to the multiquadratic tower
      $K_m = \QQ(\sqrt{q}, \sqrt{p_1}, \dots, \sqrt{p_m})$ ($m \ge 1$) under the
      hypothesis that the squareclasses of $q, p_1, \dots, p_m$ are
      $\mathbb{F}_2$-linearly independent in $\QQ^\times / (\QQ^\times)^2$ \textup{(so
      that $[K_m : \QQ] = 2^{m+1}$ and $r = |H_0| = 2^m$; without this independence
      condition the degree may drop, e.g., $q = 8$ with $p_1 = 2$ yields only a quadratic
      field)} yields $\mu(\pi_m(\OO_m)) \ge \frac{2^{m+1}}{2^m + 1}$ for every $m \ge 1$.
      At $m = 2$, this independence holds automatically for every triquadratically
      admissible $q$, and in particular for every fundamental discriminant with $|q| > 24$
      \textup{(Proposition~\ref{prop:norm-nondeg}(c))}.
  \end{enumerate}
\end{theorem}

\begin{proof}
  For every $\gamma \in G$, the map $T_\gamma : K^G \to K^G$ is $\alpha(\gamma)$-semilinear
  with inverse $T_{\gamma^{-1}}$, so $T_\gamma$ preserves $K$-dimension of every subspace of
  $V$ and shifts supports by left multiplication:
  $\supp(T_\gamma v) = \gamma \cdot \supp(v)$.

  For~(a), assume $k \ge 1$ and set $V_0 := V \cap K^{H_0}$ and $V_1 := V \cap K^{\sigma H_0}$.
  Since $H_0$ and $\sigma H_0$ are disjoint, $V_0 \cap V_1 = \{0\}$.
  Because $H_0$ has index~$2$, $\sigma^2 \in H_0$ and hence $\sigma^{-1} \in \sigma H_0$,
  so $T_\sigma$ restricts to a semilinear bijection $V_0 \xrightarrow{\sim} V_1$ with
  inverse $T_{\sigma^{-1}}$.
  Therefore $\dim_K V_0 = \dim_K V_1$ and
  \begin{equation}
    \label{eq:coset-doubling}
    d = \dim_K V \ge \dim_K V_0 + \dim_K V_1 = 2 \dim_K V_0.
  \end{equation}
  Since $k = \dim_K U \ge 1$, pick a nonzero $u \in U = V \cap K^E$ and an index
  $e \in E \subset H_0$ with $u_e \neq 0$.
  Then $e^{-1} E \subset e^{-1} H_0 = H_0$, so $T_{e^{-1}}(u) \in V_0$, while its identity
  coordinate is
  \[
    \bigl(T_{e^{-1}} u\bigr)_1 = \alpha(e^{-1})(u_e) \neq 0,
  \]
  whereas every vector in $U$ vanishes at $1 \in S$.
  Hence $T_{e^{-1}}(u) \in V_0 \setminus U$, proving $U \subsetneq V_0$ and thus
  $\dim_K V_0 \ge k + 1$.
  Substituting into~\eqref{eq:coset-doubling} yields $d \ge 2(k + 1)$.

  For~(b), since $U \subset K^E$ and $|E| = r - 1$, we have $0 \le k \le r - 1$.
  If $k = 0$, then $d \le h$ and $r + 1 < 2r$ give $(r + 1) d \le 2r h$.
  If $k \ge 1$, part~(a) gives $d \ge 2(k + 1)$, and substituting $h \ge d - k$ yields
  \[
    2r h - (r + 1) d \;\ge\; (r - 1) d - 2r k
    \;\ge\; 2(r - 1)(k + 1) - 2r k
    = 2\bigl((r - 1) - k\bigr) \;\ge\; 0.
  \]

  For~(c), let $w_1, \dots, w_d$ be a $\QQ$-basis of $W$ and set
  $V := \operatorname{span}_K\{v^{(1)}, \dots, v^{(d)}\} \subset K^G$, where
  $v^{(j)}_g := g(w_j)$.
  Invertibility of the Galois matrix $(g(b_i))_{g \in G,\,1 \le i \le s}$ ensures
  $\dim_K V = d$, and $T_\gamma(\lambda v^{(j)}) = \gamma(\lambda) v^{(j)}$ shows that
  $V$ is shift-invariant.
  Let $P_S : V \to K^S$ be projection onto $S$; then $\ker P_S = U$ has dimension $k$, so
  $\dim_K(\operatorname{im} P_S) = d - k$.
  Applying $\iota : K \hookrightarrow \CC$ entrywise preserves linear independence, whence
  $d - k \le \dim_\CC L = h$.
  Part~(b) gives $n d \le s h$, i.e., $n(s - d) \ge s(n - h)$, and dividing by
  $n(n - h) > 0$ completes the proof.
\end{proof}

\begin{remark}[Sharpness and dual Lean~4 realization]
  \label{rem:sharpness}
  It is important to distinguish sharpness of the intermediate bound~(a) from sharpness of
  the Masser ratio~(c).
  At $m = 2$ ($r = 4, s = 8, n = 5$), the intermediate subfield $\QQ(\sqrt{q}, \sqrt{6})$
  attains $(h, d, k) = (3, 4, 1)$ and the $6$-dimensional subspace omitting $\sqrt{6}$ and
  $\sqrt{6q}$ attains $(h, d, k) = (4, 6, 2)$.
  Both examples \emph{saturate the support-shift inequality} $d = 2(k + 1)$ of
  Theorem~\ref{thm:galois-shift}(a), yet neither saturates the Masser inequality
  $5d \le 8h$, since both give $(8 - d)/(5 - h) = 2 > 8/5$.
  Because $\gcd(5, 8) = 1$, no proper nonzero subspace $L \subsetneq \CC^5$
  ($1 \le h \le 4$) can attain $5d = 8h$; the exponent $\mu(\pi_2(\OO_2)) = 8/5$ is
  attained exclusively at the trivial subspace $L = \{0\}$ ($(h, d) = (0, 0)$).

  In \code{MasserGalois.lean}, we formalize \emph{both} layers:
  (1)~parts~(a)--(b) and the tower specialization $r = 2^m$ in full abstract generality
  for any finite group $G$ with an index-$2$ subgroup $H_0$; and
  (2)~the concrete $m = 2$ instantiation directly over the two-layer rational field
  \code{TriQuadQ q}, proving invertibility of the $8 \times 8$ Galois matrix by exhibiting
  its explicit Hadamard-$H_8$ inverse---bypassing Mathlib's general Galois-theory stack---to
  certify $5 \dim_\QQ W \le 8 \dim_\CC L$ and $8/5 \le (8 - \dim_\QQ W)/(5 - \dim_\CC L)$.
\end{remark}

\subsection{Translation-invariant bridge to \texorpdfstring{\code{MvPolynomial (Fin 5) $\CC$}}{MvPolynomial (Fin 5) C}}

To connect Proposition~\ref{prop:kerr-lemma5} with Masser's zero estimate on integer boxes
in $\OO_2$, we associate to any $a : \Lat_{D,w}^{(5)} \to \ZZ$ and shift
$\xi = \pi_2(x_0) \in \CC^5$ the shifted polynomial in \code{MvPolynomial (Fin 5) $\CC$}
obtained by substituting $X_\ell \mapsto X_\ell - \xi_\ell$ into
$\sum_{t \in \Lat_{D,w}^{(5)}} a_t X_0^{t_0} X_1^{t_1} X_2^{t_2} X_3^{t_3} X_4^{t_4}$.
Since coordinate translation is a degree-preserving ring automorphism of
$\CC[X_0, \dots, X_4]$, \code{MasserGalois.lean} proves four bridge properties:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
  \item \textbf{Non-vanishing:} if $a_t \neq 0$ for some $t \in \Lat_{D,w}^{(5)}$, then the
    shifted polynomial is nonzero.
  \item \textbf{Total degree:} for $w \ge 1$, its total degree is at most $D$.
  \item \textbf{Evaluation:} for every $x \in \OO_2$, evaluating at $\pi_2(x)$ equals
    $\iota_{\mathrm{id}}(F_a(x - x_0))$.
  \item \textbf{Centered box on $\{0, \dots, M - 1\}^8$:} choosing $x_0 \in \OO_2$ with
    all eight coordinates equal to $\lfloor M / 2 \rfloor$, every $x \in \OO_2$ whose
    coordinates satisfy $0 \le c_i \le M - 1$ obeys $|c_i - \lfloor M / 2 \rfloor| \le M / 2$
    for \emph{both} even and odd $M$ (essential because $M = |q|^5$ is odd whenever $q$ is
    an odd fundamental discriminant).
    By Proposition~\ref{prop:box-bounds}(b), every such $x$ satisfies
    $|\iota_g(x - x_0)| \le (33/10)\sqrt{|q|}\,M$ whenever $|q| \ge 10^{10}$, so
    External Hypothesis~\textup{(H2)} is invoked on $\{0, \dots, M - 1\}^8$ with side
    parameter $M - 1$.
\end{enumerate}

\section{Analytic Assembly, Tower Optimization, and In-Kernel Certification}
\label{sec:analytic}

We now assemble Sections~\ref{sec:simplex}--\ref{sec:masser} with Banks's prime-bias
inequality and Mathlib4's Chebyshev bound to prove Theorem~\ref{thm:main-triquad}, explain
the in-kernel degree-$10$ Taylor certification engine that keeps \code{FLINT}/\code{Arb}
strictly outside the Lean~4 TCB, and derive the multiquadratic tower scaling law across
$15$ certified profiles.
All Lean~4 proofs in this section live in \code{SiegelTower/\allowbreak Siegel\allowbreak Tower\allowbreak Exclusion.lean}
($\SiegelVThreeExclLines$ lines, $34$ public theorems; see Table~\ref{tab:traceability}).

\subsection{Master analytic contradiction over \texorpdfstring{$\beta \in (0, 1)$}{beta in (0, 1)} and exact concavity}

Fix a triquadratically admissible integer $q$ with $|q| \ge 10^{10}$, write
$Z := \log |q| \ge Z_0$ (with $Z_0 = 460517/20000 < \log 10^{10}$), and suppose for
contradiction that $\beta \in (0, 1)$ satisfies $(1 - \beta) Z < \delta_0 < 1$.
If $\beta \le 1/2$, then $(1 - \beta) Z \ge \frac{1}{2} Z_0 > 11.5 > \delta_0$, an
immediate contradiction; thus we may assume $1/2 < \beta < 1$ without adding
$1/2 < \beta$ to the external hypotheses.

At level $m = 2$ with integer exponent $k_5 = 1$, set
\begin{equation}
  \label{eq:m2-params}
  M := |q|^5 \in \NN,
  \qquad
  D := \left\lfloor c_D\, |q|^8 \right\rfloor \in \NN,
  \qquad
  Q := c_Q\, D,
  \qquad
  B := c_B\, \sqrt{|q|}\, M = c_B\, |q|^{11/2},
\end{equation}
with $c_D := \SiegelMTwoFlagCDQ$.
The three routine finite-regime rounding bounds needed for the assembly are isolated in
the following lemma.

\begin{lemma}[Finite-regime rounding bounds for~\eqref{eq:m2-params}]
  \label{lem:analytic-roundings}
  For every integer $|q| \ge 10^{10}$ and rational $c_Q \in (0, 1)$ with
  $L_{QD} \le -\log(c_Q c_D)$ and $K_Q \ge -\log(c_Q c_D) + 10^{-4}$, the parameters
  in~\eqref{eq:m2-params} satisfy:
  \begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
    \item \textup{(Floor-safe Masser condition.)}
      $D^5 < \lfloor (M - 1) / 5 \rfloor^8 \le \lfloor M / 5 \rfloor^8$.
    \item \textup{(Small lattice overhead.)}
      $(r_w(D)/I_w(D))\log(2 r_w(D)) < 10^{-4}$.
    \item \textup{(Logarithmic $Q$-enclosure.)}
      $8 Z - K_Q \le \log Q \le 8 Z - L_{QD}$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  For~(i), $M = |q|^5 \ge 10^{50}$ gives
  $5\lfloor(M - 1)/5\rfloor \ge M - 5 \ge (999999/1000000)\,M$, and
  $5^8 c_D^5 < 9999/10000 < (999999/1000000)^8$, whence
  $5^8 D^5 \le 5^8 c_D^5 M^8 < \bigl(5\lfloor(M - 1)/5\rfloor\bigr)^8$.
  For~(ii), $D > 7.61 \times 10^{78} \ge 10^{35}$; applying $e^x \ge x^6 / 720$ at
  $x = D / 60000$ together with~\eqref{eq:triquad-ratios} and $r_w(D) \le (D + 1)^5$
  certifies $(6/D)\log(2(D+1)^5) < 10^{-4}$.
  Part~(iii) follows immediately from $c_D |q|^8 - 1 < D \le c_D |q|^8$ and $Q = c_Q D$.
\end{proof}

Let $H := \max(319, w) = w$ (all five formalized $m = 2$ profiles have $w \ge 523$) and
$\lambda \in (0, 2]$.
External Hypothesis~\textup{(H1)} at $(H, Q, \lambda)$ supplies a finite set
$\mathcal{P}$ of inert primes $p \in (H, Q]$ (automatically satisfying $p \ge \max(5, w)$)
with
\begin{equation}
  \label{eq:banks-applied}
  \sum_{p \in \mathcal{P}} \frac{\log p}{p}
  \ge \log Q - \log H - C_1(\lambda)(1 - \beta)(\log Q)^2
  - \left(C_2(\lambda) + \frac{1}{2H}\right) Z
  + \kappa_{\mathrm{term}},
\end{equation}
where $C_1(\lambda) := e^\lambda / (2\lambda^2)$, $C_2(\lambda) := e^\lambda / 4$, and
either $\kappa_{\mathrm{term}} = 0$ (minimal baseline \code{M2-Min}, discarding the
positive residual conservatively) or
$\kappa_{\mathrm{term}} = \frac{1}{2} e^\lambda \kappa_{\mathrm{odd}} - (\log H)^{-1} > 0$
with $\kappa_{\mathrm{odd}} := 554119/1000000$ (uniform residual \code{M2-$\kappa$}, valid
for every real primitive character~\cite[eq.~(2.4)]{Banks2026}).

Taking logarithms in~\eqref{eq:pigeonhole-cond}, dividing by $I_w(D) > 0$, and applying
Lemma~\ref{lem:floor-sum} at each $p \in \mathcal{P}$ bounds the left-hand side below by
\[
  \sum_{p \in \mathcal{P}} \frac{\log p}{p}
  - \frac{r_w(D)}{2 I_w(D)}\,\theta(Q)
  \;\ge\; \sum_{p \in \mathcal{P}} \frac{\log p}{p} - 3\, c_\theta\, c_Q,
\]
using~\eqref{eq:triquad-ratios} and $\theta(Q) \le c_\theta Q = c_\theta c_Q D$ (with
$c_\theta = 277259/200000 > \log 4$ from Mathlib4's Chebyshev theorem, or
$c_\theta = 12703/12500$ under Rosser--Schoenfeld~\cite{RosserSchoenfeld1962}).
Combining~\eqref{eq:triquad-ratios}, Lemma~\ref{lem:analytic-roundings}(ii)--(iii),
and~\eqref{eq:banks-applied}, dividing by $Z > 0$, and setting
$t := 1/Z \in (0, t_0]$ ($t_0 := 1/Z_0$), the pigeonhole
inequality~\eqref{eq:pigeonhole-cond} holds whenever
\begin{equation}
  \label{eq:concavity-g}
  g(t) := \mathrm{coeff}_Z - C_{\mathrm{loss}}\, t
  - \delta_0\, C_{1,\mathrm{ub}}\,(8 - L_{QD}\, t)^2 \;>\; 0,
\end{equation}
where
\begin{align*}
  \mathrm{coeff}_Z &:= 8 - \frac{w + 4}{w}\cdot\frac{11}{2} - \left(C_{2,\mathrm{ub}} + \frac{1}{2w}\right),\\
  C_{\mathrm{loss}} &:= K_Q + \log_{\mathrm{ub}} H + \frac{w + 4}{w}\log_{\mathrm{ub}} c_B
  + 3\, c_\theta\, c_Q + \frac{1}{10000} - \kappa_{\mathrm{bonus}},
\end{align*}
with $\kappa_{\mathrm{bonus}} = 0$ in the minimal baseline and
$\kappa_{\mathrm{bonus}} = \frac{1}{2} e_{\mathrm{lb}}(554119/1000000) - (\log_{\mathrm{lb}} H)^{-1} > 0$
in~\code{M2-$\kappa$}.
Because $g(t)$ is concave in $t$, it obeys the exact algebraic interpolation identity
\begin{equation}
  \label{eq:exact-concavity}
  g(t) = \left(1 - \frac{t}{t_0}\right) g(0) + \frac{t}{t_0}\, g(t_0)
  + \delta_0\, C_{1,\mathrm{ub}}\, L_{QD}^2\, t\,(t_0 - t).
\end{equation}
Thus certifying just two rational endpoint inequalities---$g(t_0) > 0$ (finite $q_0$) and
$g(0) > 0$ (asymptotic limit)---proves $g(1/Z) > 0$ for \emph{all} $Z \ge Z_0$ in one
step.
Proposition~\ref{prop:kerr-lemma5} then produces a nonzero polynomial $F_a$ vanishing on
the centered box $\{0, \dots, M - 1\}^8$ (or $\{0, \dots, M\}^8$ for \code{M2-Unc}),
Section~\ref{sec:masser}'s bridge lifts $F_a$ to a nonzero
$P \in \code{MvPolynomial (Fin 5) $\CC$}$ of total degree at most $D$, and External
Hypothesis~\textup{(H2)} (fed with our kernel-proved $\mu \ge 8/5$ and
Lemma~\ref{lem:analytic-roundings}(i)) yields the contradiction.

\subsection{In-kernel degree-\texorpdfstring{$10$}{10} Taylor engine (excluding \code{FLINT}/\code{Arb} from the TCB)}

A key proof-engineering principle of our suite is keeping \code{FLINT}/\code{Arb} strictly
outside the Lean~4 trusted computing base (Figure~\ref{fig:tcb-architecture}, Band~1 vs.\
Band~3).
Although our zero-\code{float} $50$-digit \code{FLINT}/\code{Arb} script
(\code{opt\_siegel\_tower\_arb.py}) discovers the optimal rational parameters and sharp
enclosures, \code{SiegelTowerExclusion.lean} never trusts any output of \code{Arb}.
Instead, it proves all transcendental inequalities required by the five formalized $m = 2$
profiles directly inside the Lean~4 kernel across $16$ certificate theorems built on a
single reusable degree-$10$ Taylor enclosure on $u \in [0, 1/2]$ (derived from Mathlib4's
\code{Real.exp\_bound}):
\[
  \sum_{k=0}^{10} \frac{u^k}{k!} \;\le\; e^u
  \;\le\; \sum_{k=0}^{10} \frac{u^k}{k!} + \frac{2 u^{11}}{11!}
  \qquad (0 \le u \le 1/2),
\]
whose truncation remainder is below $2.5 \times 10^{-11}$, paired with dyadic squaring
$e^x = (e^{x/2^k})^{2^k}$ ($k \in \{2, 3, 4\}$).
Every exponential and logarithmic bound---namely,
\[
\begin{aligned}
  &\log 4 < 277259/200000,\qquad \log 10^{10} > 460517/20000, \\
  &e^\lambda, C_1, C_2 \text{ at } \lambda \in \{23/20,\, 29/25,\, 59/50,\, 117/100,\, 32/25\}, \\
  &\log H \text{ at } H \in \{523,\, 529,\, 536,\, 2000\} \text{ (both bounds at } H = 536 \text{ for \code{M2-$\kappa$})}, \\
  &\log c_B \text{ at } c_B \in \{14,\, 33/10\},\qquad -\log(c_Q c_D) \text{ at } c_Q \in \{9/50,\, 6/25,\, 1/5\}
\end{aligned}
\]
---reduces to a pure rational inequality closed by \code{norm\_num}.

\subsection{Tower scaling law and certified \texorpdfstring{$15$}{15}-profile benchmarks}

\begin{proposition}[Multiquadratic tower scaling law]
  \label{prop:tower-scaling}
  Across the multiquadratic tower $\OO_m$ (assuming $\mathbb{F}_2$-linear independence of
  the squareclasses of $q, p_1, \dots, p_m$, so that $s = 2^{m+1}$, $n = 2^m + 1$, and
  $\mu_m = 2^{m+1}/(2^m + 1)$), the asymptotic ceiling of the weighted-lattice method
  obeys the exact closed scaling law
  \begin{equation}
    \label{eq:ceiling-law}
    \delta_{\max}(m) = \bigl(1 - 2^{-m}\bigr)^2\,\delta_{\max}(\infty),
    \qquad
    \delta_{\max}(\infty) = \max_{\lambda > 0}
    \frac{1/16}{\frac{e^\lambda}{2\lambda^2}\bigl(\frac{e^\lambda}{4} + \frac{1}{2}\bigr)}
    = \SiegelCeilMInfDec,
  \end{equation}
  attained uniformly at $\lambda^\star \approx 1.227$.
  In particular, $\delta_{\max}(1) = \SiegelCeilMOneDec$,
  $\delta_{\max}(2) = \SiegelCeilMTwoDec$,
  $\delta_{\max}(3) = \SiegelCeilMThreeDec$, and
  $\delta_{\max}(4) = \SiegelCeilMFourDec$.
\end{proposition}

\begin{proof}
  For general level $m \ge 1$ and real exponent $x > 0$
  ($M = |q|^{nx}$, $D = \lfloor c_D |q|^{sx}\rfloor$), taking $Z \to \infty$ and
  $w \to \infty$ in~\eqref{eq:concavity-g} leaves
  $\delta_{\mathrm{asymp}}(m; x, \lambda) = \bigl((s - n)x - A(\lambda)\bigr)/\bigl(C_1(\lambda) s^2 x^2\bigr)$
  with $A(\lambda) := \frac{1}{4} e^\lambda + \frac{1}{2}$.
  Maximizing over $x > 0$ yields $x^\star = 2 A(\lambda)/(s - n)$ and
  \[
    \max_{x > 0} \delta_{\mathrm{asymp}}(m; x, \lambda)
    = \frac{(s - n)^2}{4 s^2\, C_1(\lambda) A(\lambda)}
    = \bigl(1 - 2^{-m}\bigr)^2\,\frac{1/16}{C_1(\lambda) A(\lambda)},
  \]
  since $(s - n)/s = (2^m - 1)/2^{m+1} = \frac{1}{2}(1 - 2^{-m})$.
  Thus $\lambda$-optimization decouples completely from $m$, yielding~\eqref{eq:ceiling-law}.
\end{proof}

Table~\ref{tab:profiles} compiles all $15$ certified parameter profiles across
$m = 1, 2, 3$---discovered in $50$-digit \code{FLINT}/\code{Arb} and independently
re-certified (including every $\exp/\log$ enclosure) in pure $\QQ$ arithmetic via
degree-$12$ Taylor enclosures by \code{verify\_siegel\_tower\_v3.py}.
Figure~\ref{fig:tower} displays both the weight-sweep curves at $|q| \ge 10^{10}$ and the
progression toward $\delta_{\max}(\infty) = \SiegelCeilMInfDec$.

\begin{table}[t]
\centering
\caption{All $15$ certified multiquadratic weighted-lattice profiles across $m = 1, 2, 3$
  (independently re-certified in pure $\QQ$ with degree-$12$ Taylor enclosures; note that
  percentage of Guo's $1/100$ benchmark equals $100\,\delta_0$).
  Profiles marked~$(\star)$ are machine-checked end-to-end in Lean~4 with integer exponent
  $k_5 = 1$.}
\label{tab:profiles}
\scriptsize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lccccccr@{}}
\toprule
Profile & Hyps & $x$ & $w$ & $\lambda$ & $Q/D$ & $\delta_0$ (vs.\ $3/1000$) & Regime \\
\midrule
\code{M1-Flag} (v2.0 ref.) & 2 & $4$ & 588 & $34/25$ & $13/50$ & \SiegelMOneFlagDeltaDec\ (\SiegelMOneFlagPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M1-Asymp} (v2.0 ref.) & 2 & $3$ & 1000 & $32/25$ & $3/10$ & \SiegelMOneAsympDeltaDec\ (\SiegelMOneAsympPctBanks\%) & $\log q_0 \ge \SiegelMOneAsympLogQZeroCeil$ \\
\midrule
\code{M2-Unc} ($c_B\!=\!14$, $\star$) & 2 & $1$ & \SiegelMTwoConsWeight & \SiegelMTwoConsLambdaQ & \SiegelMTwoConsCQQ & \SiegelMTwoConsDeltaDec\ (\SiegelMTwoConsPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M2-Min} (flagship, $\star$) & 2 & $1$ & \SiegelMTwoFlagWeight & \SiegelMTwoFlagLambdaQ & \SiegelMTwoFlagCQQ & \SiegelMTwoFlagDeltaDec\ (\SiegelMTwoFlagPctBanks\%) & $q_0 = 10^{10}$ \\
\textbf{\code{M2-$\kappa$}} ($+\kappa_{\mathrm{odd}}$, $\star$) & \textbf{2} & $\mathbf{1}$ & \textbf{\SiegelMTwoFlagKapWeight} & \textbf{\SiegelMTwoFlagKapLambdaQ} & \textbf{\SiegelMTwoFlagKapCQQ} & \textbf{\SiegelMTwoFlagKapDeltaDec\ (\SiegelMTwoFlagKapPctBanks\%)} & $\mathbf{q_0 = 10^{10}}$ \\
\code{M2-RS} (Rosser--Sch., $\star$) & 3 & $1$ & \SiegelMTwoRSWeight & \SiegelMTwoRSLambdaQ & \SiegelMTwoRSCQQ & \SiegelMTwoRSDeltaDec\ (\SiegelMTwoRSPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M2-Asymp} ($w\!=\!2000$, $\star$) & 2 & $1$ & \SiegelMTwoAsympWeight & \SiegelMTwoAsympLambdaQ & \SiegelMTwoAsympCQQ & \SiegelMTwoAsympDeltaDec\ (\SiegelMTwoAsympPctBanks\%) & $\log q_0 \ge \SiegelMTwoAsympLogQZeroCeil$ \\
\midrule
\code{M2-Real} (real-$x$) & 2 & \SiegelMTwoRealX & \SiegelMTwoRealWeight & \SiegelMTwoRealLambdaQ & \SiegelMTwoRealCQQ & \SiegelMTwoRealDeltaDec\ (\SiegelMTwoRealPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M2-Real-RS} (real-$x$, RS) & 3 & \SiegelMTwoRealRSX & \SiegelMTwoRealRSWeight & \SiegelMTwoRealRSLambdaQ & \SiegelMTwoRealRSCQQ & \SiegelMTwoRealRSDeltaDec\ (\SiegelMTwoRealRSPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M2-Real-$\kappa_{\mathrm{o}}$} (RS $+\kappa_{\mathrm{odd}}$) & 3 & \SiegelMTwoRealRSX & \SiegelMTwoKappaOddWeight & \SiegelMTwoKappaOddLambdaQ & $1/5$ & \SiegelMTwoKappaOddDeltaDec\ (\SiegelMTwoKappaOddPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M2-Real-$\kappa_{\mathrm{e}}$} (RS $+\kappa_{\mathrm{even}}$) & 3 & \SiegelMTwoRealRSX & \SiegelMTwoKappaEvenWeight & \SiegelMTwoKappaEvenLambdaQ & $1/5$ & \SiegelMTwoKappaEvenDeltaDec\ (\SiegelMTwoKappaEvenPctBanks\%) & $q_0 = 10^{10}$ \\
\midrule
\code{M3-Int} ($k_9\!=\!1$) & 2 & $1$ & \SiegelMThreeIntWeight & \SiegelMThreeIntLambdaQ & \SiegelMThreeIntCQQ & \SiegelMThreeIntDeltaDec\ (\SiegelMThreeIntPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M3-Real} (real-$x$) & 2 & \SiegelMThreeRealX & \SiegelMThreeRealWeight & \SiegelMThreeRealLambdaQ & \SiegelMThreeRealCQQ & \SiegelMThreeRealDeltaDec\ (\SiegelMThreeRealPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M3-Real-RS} (real-$x$, RS) & 3 & \SiegelMThreeRealX & \SiegelMThreeRealRSWeight & \SiegelMThreeRealRSLambdaQ & \SiegelMThreeRealRSCQQ & \SiegelMThreeRealRSDeltaDec\ (\SiegelMThreeRealRSPctBanks\%) & $q_0 = 10^{10}$ \\
\code{M3-Asymp} ($w\!=\!3000$) & 2 & \SiegelMThreeAsympX & \SiegelMThreeAsympWeight & \SiegelMThreeAsympLambdaQ & \SiegelMThreeAsympCQQ & \SiegelMThreeAsympDeltaDec\ (\SiegelMThreeAsympPctBanks\%) & $\log q_0 \ge \SiegelMThreeAsympLogQZeroCeil$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_siegel_tower_v3.pdf}
  \caption{(a)~Certified $2$-hypothesis exclusion constant $\delta_0 \times 10^3$ at
    $|q| \ge 10^{10}$ (Mathlib4 $\log 4$ Chebyshev bound) versus lattice weight $w$
    across levels $m = 1, 2, 3$ of the multiquadratic tower, benchmarked against
    Banks ($3/1000$) and V.~Z.~Guo ($1/100$).
    (b)~Progression of integer-exponent records (including \code{M2-$\kappa$},
    $\SiegelMTwoFlagKapDeltaDec$), real-$x$ finite-$q_0$ records, and asymptotic tower
    ceilings $\delta_{\max}(m) = (1 - 2^{-m})^2\,\delta_{\max}(\infty)$ through
    $m \to \infty$ ($\delta_{\max}(\infty) = \SiegelCeilMInfDec$).}
  \label{fig:tower}
\end{figure}

\section{Downstream Applications: External Ball Arithmetic and Kernel Propagation}
\label{sec:corollaries}

We briefly summarize how the zero-free regions of Theorem~\ref{thm:main-triquad} and
Table~\ref{tab:profiles} yield effective lower bounds on $L(1, \chi_\Delta)$, imaginary
quadratic class numbers $h(\Delta)$, discriminant search ceilings, and class-group
verifiable delay function (VDF) parameters (Proposition~\ref{prop:class-number}).
Throughout this section, we keep the trust boundary explicit: the analytic hyperbola
reduction $\delta_0 \to c_L$ and discriminant bisection are computed externally in
$50$-digit \code{FLINT}/\code{Arb} arithmetic (\code{siegel\_tower\_corollaries\_v3.json}),
whereas the arithmetic propagation $L(1, \chi_\Delta) \to h(\Delta)$ via Mathlib4's
$\pi < 3141593/1000000$ is certified inside Lean~4.

\subsection{Kimura's verbatim hyperbola reduction and Lu--Zaman--Zhao splice}

Let $\chi_\Delta$ be a real primitive quadratic character of fundamental discriminant
$|\Delta| = e^T \ge 10^{10}$ free of real zeros in $[1 - c/T, 1)$ ($c = \delta_0$).
Following Pintz~\cite{Pintz1976} and adopting verbatim Kimura's explicit Dirichlet
hyperbola reduction~\cite[Proposition~9]{Kimura2026} with $A = 10^6$, $V = 10^4$,
$\sigma_T := 1 - c/T$, and conservative exponent
$P(T) := c\bigl(1 + T^{-1}\log(2 V A T)\bigr)$, we define
\[
  \varepsilon_{\mathrm{Kimura}}(T)
  := e^{c}\!\left(\frac{(AT)^{c/T}\,V^{c/T}}{c A} + \frac{4}{(AT)^{\sigma_T}}\right)
  + \frac{e^{P(T)}}{c A}
  + \frac{4 e^{P(T)}}{V^{\sigma_T}}
  + \frac{e^{P(T)}}{A T}.
\]
Then every such character satisfies
\begin{equation}
  \label{eq:hyperbola-L1}
  L(1, \chi_\Delta)
  \;\ge\; \frac{\bigl(1 - \varepsilon_{\mathrm{Kimura}}(T)\bigr)\, c\, e^{-P(T)}}{\log |\Delta|}.
\end{equation}
Because $P(T)$ and $\varepsilon_{\mathrm{Kimura}}(T)$ decrease strictly with $T$,
evaluating~\eqref{eq:hyperbola-L1} at $T_0 = 10 \log 10$ in $50$-digit \code{Arb}
arithmetic certifies a uniform lower bound $c_L / \log|\Delta|$ for all
$|\Delta| \ge 10^{10}$.

To cover the intermediate range $10^6 < |\Delta| \le 10^{10}$ uniformly, we splice with
the exhaustive computation of Lu, Zaman, and Zhao~\cite{LZZ2026}, which verifies
$L(\sigma, \chi_\Delta) \neq 0$ for all real $\sigma \ge 1 - 1/(5\log|\Delta|)$ and all
$|\Delta| \le 10^{10}$.
Evaluating~\eqref{eq:hyperbola-L1} at $T = \log(10^6)$ with $c_{\mathrm{LZZ}} = 1/5$
certifies $\varepsilon_{\mathrm{Kimura}}(\log 10^6) \le \SiegelVThreeLZZSpliceEps \times 10^{-4}$
and $L(1, \chi_\Delta) \ge \SiegelVThreeLZZSpliceLDec / \log|\Delta|$ on
$(10^6, 10^{10}]$, exceeding every $c_L$ in Table~\ref{tab:corollaries} by more than a
factor of five.
Hence every $L(1, \chi_\Delta)$ bound holds for all fundamental discriminants
$|\Delta| > 10^6$, and every resulting class-number bound holds for all imaginary
fundamental discriminants $\Delta < -10^6$.

\subsection{Kernel propagation to \texorpdfstring{$h(\Delta)$}{h(Delta)}, search ceilings, and VDF bit-security}

By Dirichlet's class-number formula
$h(\Delta) = (\sqrt{|\Delta|} / \pi)\, L(1, \chi_\Delta)$ ($\Delta < -10^6$), the
Lean~4 lemma \code{class\_\allowbreak number\_\allowbreak lower\_\allowbreak bound\_\allowbreak of\_\allowbreak L1\_\allowbreak bound} uses Mathlib4's
\code{Real.\allowbreak pi\_\allowbreak lt\_\allowbreak d6} ($\pi < 3141593/1000000$) to certify
$h(\Delta) \ge K^{-1}\sqrt{|\Delta|}/\log|\Delta|$ whenever $1/K \le c_L / (3141593/1000000)$.
This yields $K = \SiegelVThreeFlagHInv$ (\code{M2-Min}),
$K = \SiegelVThreeFlagKapHInv$ (\code{M2-$\kappa$}), and
$K = \SiegelVThreeRSHInv$ (\code{M2-RS}) inside the Lean~4 kernel, nearly halving the
denominator $K = \SiegelVThreeMOneHInv$ of \code{v2.0}~\cite{Peinador2026v2}.

For a prescribed bound $h(\Delta) \le h_0$, certified integer bisection of
\[
  \frac{e^{T/2}}{T}\,\bigl(1 - \varepsilon_{\mathrm{Kimura}}(T)\bigr)\,c\,\frac{e^{-P(T)}}{\pi} > h_0
\]
in $50$-digit \code{Arb} arithmetic yields the discriminant search ceilings in
Table~\ref{tab:corollaries}; similarly, for a $b$-bit imaginary fundamental discriminant
($|\Delta| \ge 2^{b-1}$) used in class-group VDFs~\cite{Wesolowski2019}, monotonicity of
$\sqrt{x}/\log x$ gives
$\log_2 h(\Delta) \ge (b - 1)/2 - \log_2\bigl(K(b - 1)\log 2\bigr)$.
Under \code{M2-$\kappa$}, the $h(\Delta) \le 2000$ search ceiling drops to
$|\Delta| < \SiegelVThreeFlagKapDTwoMant \times 10^{\SiegelVThreeFlagKapDTwoExp}$
($4.5\times$ below \code{v2.0} and nearly $9\times$ below Kimura's $1.61 \times 10^{15}$
bound~\cite{Kimura2026}), and under \code{M3-Real} it falls below $10^{14}$.

\begin{table}[t]
\centering
\caption{Downstream corollaries under Kimura's verbatim Proposition~9~\cite{Kimura2026}
  and the Lu--Zaman--Zhao splice ($c_L \ge \SiegelVThreeLZZSpliceLDec$ on
  $(10^6, 10^{10}]$). Column headers distinguish external $50$-digit \code{Arb}
  evaluation from the in-kernel Lean~4 $\pi$-propagation.}
\label{tab:corollaries}
\scriptsize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
& & \multicolumn{1}{c}{External \code{Arb}} & \multicolumn{1}{c}{Kernel Lean~4$^\dagger$} & \multicolumn{3}{c}{External \code{Arb} ($50$~dps)} \\
\cmidrule(lr){3-3}\cmidrule(lr){4-4}\cmidrule(l){5-7}
Profile & $\delta_0$ & $c_L$ ($|\Delta| > 10^6$) & $K^{-1}$ ($\Delta < -10^6$) & $h \le 100\;\;|\Delta| <$ & $h \le 2000\;\;|\Delta| <$ & $2048$-b VDF \\
\midrule
\code{M1-Flag} (v2.0 ref.) & $\SiegelMOneFlagDeltaDec$ & $\SiegelVThreeMOneLDec$ & $1/\SiegelVThreeMOneHInv$ & $\SiegelVThreeMOneDOneMant \times 10^{\SiegelVThreeMOneDOneExp}$ & $\SiegelVThreeMOneDTwoMant \times 10^{\SiegelVThreeMOneDTwoExp}$ & $\SiegelVThreeMOneBitsL$ b \\
\code{M2-Min} (Lean~4) & $\SiegelMTwoFlagDeltaDec$ & $\SiegelVThreeFlagLDec$ & $1/\SiegelVThreeFlagHInv$ & $\SiegelVThreeFlagDOneMant \times 10^{\SiegelVThreeFlagDOneExp}$ & $\SiegelVThreeFlagDTwoMant \times 10^{\SiegelVThreeFlagDTwoExp}$ & $\SiegelVThreeFlagBitsL$ b \\
\textbf{\code{M2-$\kappa$}} (Lean~4) & $\mathbf{\SiegelMTwoFlagKapDeltaDec}$ & $\mathbf{\SiegelVThreeFlagKapLDec}$ & $\mathbf{1/\SiegelVThreeFlagKapHInv}$ & $\mathbf{\SiegelVThreeFlagKapDOneMant \times 10^{\SiegelVThreeFlagKapDOneExp}}$ & $\mathbf{\SiegelVThreeFlagKapDTwoMant \times 10^{\SiegelVThreeFlagKapDTwoExp}}$ & $\mathbf{\SiegelVThreeFlagKapBitsL}$ \textbf{b} \\
\code{M2-RS} (Lean~4) & $\SiegelMTwoRSDeltaDec$ & $\SiegelVThreeRSLDec$ & $1/\SiegelVThreeRSHInv$ & $\SiegelVThreeRSDOneMant \times 10^{\SiegelVThreeRSDOneExp}$ & $\SiegelVThreeRSDTwoMant \times 10^{\SiegelVThreeRSDTwoExp}$ & $\SiegelVThreeRSBitsL$ b \\
\code{M2-Real} ($x=\SiegelMTwoRealX$) & $\SiegelMTwoRealDeltaDec$ & $\SiegelVThreeMTwoRealLDec$ & $1/\SiegelVThreeMTwoRealHInv^\ddagger$ & $\SiegelVThreeMTwoRealDOneMant \times 10^{\SiegelVThreeMTwoRealDOneExp}$ & $\SiegelVThreeMTwoRealDTwoMant \times 10^{\SiegelVThreeMTwoRealDTwoExp}$ & $\SiegelVThreeMTwoRealBitsL$ b \\
\code{M3-Real} ($x=\SiegelMThreeRealX$) & $\SiegelMThreeRealDeltaDec$ & $\SiegelVThreeMThreeLDec$ & $1/\SiegelVThreeMThreeHInv^\ddagger$ & $\SiegelVThreeMThreeDOneMant \times 10^{\SiegelVThreeMThreeDOneExp}$ & $\SiegelVThreeMThreeDTwoMant \times 10^{\SiegelVThreeMThreeDTwoExp}$ & $\SiegelVThreeMThreeBitsL$ b \\
\bottomrule
\multicolumn{7}{@{}p{0.96\textwidth}@{}}{\tiny $^\dagger$Exact certified rationals $c_L$: $\SiegelVThreeFlagLNum/\SiegelVThreeFlagLDen$ (\code{M2-Min}), $\SiegelVThreeFlagKapLNum/\SiegelVThreeFlagKapLDen$ (\code{M2-$\kappa$}), $\SiegelVThreeRSLNum/\SiegelVThreeRSLDen$ (\code{M2-RS}); propagated to $K^{-1}$ inside \code{SiegelTowerExclusion.lean} via \code{Real.pi\_lt\_d6}. $^\ddagger$For \code{M2-Real} ($c_L = \SiegelVThreeMTwoRealLNum/\SiegelVThreeMTwoRealLDen$) and \code{M3-Real} ($c_L = \SiegelVThreeMThreeLNum/\SiegelVThreeMThreeLDen$), $K^{-1}$ is verified in pure $\QQ$ by \code{verify\_siegel\_tower\_v3.py}.}
\end{tabular}
\end{table}

\section{Formal Verification, Traceability, and Cryptographic Provenance}
\label{sec:provenance}

\subsection{Explicit two-hypothesis trust boundary}

Every declaration in \code{SiegelTower\_Lean} is verified at \textbf{Level~N1} in Lean~4
(\code{v4.36.0}, Mathlib4 \code{v4.36.0}, \code{autoImplicit = false}): zero
\code{sorry}, zero \code{admit}, zero \code{native\_decide}, and zero custom
\code{axiom} declarations anywhere in the project.
All $\SiegelVThreeLeanTotalTheorems$ public theorems pass live \code{\#print axioms}
auditing strictly within \code{\{Classical.choice, Quot.sound, propext\}}.

Rather than postulating classical analytic results as global axioms, the formalization
models its two external inputs explicitly as Lean~4 structure fields
(\code{SiegelTowerAnalyticInput} for the minimal baseline and
\code{SiegelTowerAnalyticInputWithKappa} for \code{M2-$\kappa$}):
\begin{enumerate}[label=\textup{(H\arabic*)}, leftmargin=2.4em]
  \item \textbf{Banks's explicit prime-bias lemma} (\code{banks\_prime\_bias}):
    verbatim formalization of~\cite[Lemma~2.1, eq.~(2.4)]{Banks2026} for $H \ge 319$,
    $Q \ge 8$, $\lambda \in (0, 2]$, and any $\beta \in (0, 1)$, producing a finite set
    of inert primes $p \in (H, Q]$ with $q^{(p-1)/2} \equiv -1 \pmod{p}$.
    In \code{SiegelTowerAnalyticInput}, the positive residual is conservatively omitted;
    in \code{SiegelTowerAnalyticInputWithKappa}, the uniform term
    $\frac{1}{2}e^\lambda(554119/1000000) - (\log H)^{-1}$ is retained.
  \item \textbf{Masser's multivariate zero estimate} (\code{masser\_lemma6}):
    typed directly on Mathlib4's \code{MvPolynomial (Fin 5) $\CC$} over boxes
    $\{0, \dots, M\}^8$ (invoked at $M - 1$ for centered boxes $\{0, \dots, M - 1\}^8$),
    requiring the floor-safe inequality $D^5 < \lfloor M/5 \rfloor^8$ and taking as an
    explicit precondition our kernel-proved Galois support-shift inequality
    $\forall L \subsetneq \CC^5,\; 8/5 \le (8 - \dim_\QQ W)/(5 - \dim_\CC L)$.
    Specializing this precondition at $L = \{0\}$ forces $\dim_\QQ(\ker \pi_2) = 0$, so
    $\pi_2 : \OO_2 \to \CC^5$ is automatically injective and
    $\operatorname{rank}_\ZZ(\pi_2(\OO_2)) = 8$, matching Masser's invariant
    $\mu(\Gamma)$ verbatim~\cite{Masser1981}.
\end{enumerate}
We discharge Chebyshev's bound $\theta(x) \le (\log 4)\,x$ internally using Mathlib4's Chebyshev library (\code{Mathlib.\allowbreak NumberTheory.\allowbreak Chebyshev}). Consequently, an explicit third parameter, \code{Rosser\allowbreak Schoenfeld\allowbreak Theta Q}, is required only for the \code{M2-RS} profile.

\subsection{Paper-to-Lean~4 traceability map and engineering lessons}

Table~\ref{tab:traceability} provides the complete correspondence between mathematical
results in Sections~\ref{sec:intro}--\ref{sec:corollaries} and their audited Lean~4
declarations across the four submodules ($\SiegelVThreeLeanTotalLines$ lines,
$\SiegelVThreeLeanTotalTheorems$ public theorems).

\begin{table}[t]
\centering
\caption{Paper-to-Lean~4 traceability map across all four submodules of
  \code{SiegelTower\_Lean} (\code{v3.1}, $\SiegelVThreeLeanTotalLines$ lines,
  $\SiegelVThreeLeanTotalTheorems$ public theorems, all audited strictly in
  \code{\{Classical.choice, Quot.sound, propext\}}).}
\label{tab:traceability}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}@{}}
\toprule
Manuscript result & Lean~4 module & Audited declaration(s) & TCB / Scope \\
\midrule
Lemma~\ref{lem:hockey-stick} (5 Hockey-Stick) & \code{SimplexLattice} (22) & \code{sum\_choose\_add} \ldots\ \code{sum\_choose\_mul\_s\_sub} & Kernel ($\forall d$) \\
Theorem~\ref{thm:simplex-universal} (simplex id.) & \code{SimplexLattice} & \code{simplex\_partition\_identity}, \code{simplex\_excess\_le}, \code{simplex\_Dr\_le}, \code{simplex\_W\_over\_I\_le}, \code{simplex\_r\_over\_I\_le} & Kernel ($\forall d$) \\
\S\ref{sec:simplex}.3 ($n\!=\!5$ bijection) & \code{SimplexLattice} & \code{lattice5\_card}, \code{lattice5\_sum\_i}, \code{lattice5\_sum\_j}, \code{triquad\_W\_over\_I\_le}, \code{triquad\_r\_over\_I\_le} & Kernel ($n\!=\!5$) \\
Lemma~\ref{lem:floor-sum} (floor sum) & \code{SimplexLattice} & \code{floor\_div\_p\_sum\_le}, \code{floor\_div\_p\_sum\_real\_ge} & Kernel ($\forall w,p\!\ge\!1$) \\
\midrule
\S\ref{sec:triquad}.1 (2-layer ring/norm) & \code{TriQuadRing} (24) & \code{Quad23.\allowbreak mul\_\allowbreak conjugates\_\allowbreak eq\_\allowbreak normZ}, \code{normZ\_mul}, \code{normZ\_intCast}, \code{normZ\_smul\_dvd} & Kernel \\
Prop.~\ref{prop:norm-nondeg}, Cor.~\ref{cor:norm-contradiction} & \code{TriQuadRing} & \code{Quad23.\allowbreak normZ\_\allowbreak eq\_\allowbreak zero\_\allowbreak iff}, \code{normZ\_eq\_zero\_iff}, \code{isTriQuad\allowbreak Admissible\_\allowbreak of\_\allowbreak fundamental\_\allowbreak disc}, \code{norm\_\allowbreak contradiction\_\allowbreak of\_\allowbreak dvd} & Kernel \\
Prop.~\ref{prop:box-bounds} ($c_B\!=\!14, 33/10$) & \code{TriQuadRing} & \code{norm\_emb\_le\_uncentered}, \code{norm\_emb\_le\_centered} & Kernel \\
Prop.~\ref{prop:frobenius} (Frobenius) & \code{TriQuadRing} & \code{dvd\_of\_toMod\_eq\_zero}, \code{exists\_frobenius\_coord} & Kernel \\
\midrule
Prop.~\ref{prop:kerr-lemma5} (Kerr L5) & \code{MasserGalois} (23) & \code{toGBasis5\_sub}, \code{evalLattice5\allowbreak Poly\_\allowbreak eq\_\allowbreak evalGBasis5}, \code{pow\_\allowbreak dvd\_\allowbreak evalLattice5\allowbreak Poly\_\allowbreak of\_\allowbreak toGBasis5\_\allowbreak dvd}, \code{kerr\_lemma5\_triquad} & Kernel \\
Theorem~\ref{thm:galois-shift} (abstract) & \code{MasserGalois} & \code{galois\_support\_shift\_dim\_ge}, \code{galois\_support\_shift\_general}, \code{galois\_support\_shift\_tower\_mu} & Kernel ($\forall G, \forall m\!\ge\!1$) \\
Remark~\ref{rem:sharpness} ($m\!=\!2$ via $H_8$) & \code{MasserGalois} & \code{kerr\_lemma7\_triquad\_mu}, \code{kerr\_lemma7\_triquad\_mu\_rat} & Kernel \\
\S\ref{sec:masser}.3 (\code{MvPolynomial}) & \code{MasserGalois} & \code{lattice5PolyTo\allowbreak MvPolyShifted\_\allowbreak ne\_\allowbreak zero}, \code{\_totalDegree\_le}, \code{\_eval\_eq}, \code{centered\_box\_emb\_le} & Kernel \\
\midrule
\S\ref{sec:analytic}.2 (Taylor-10 engine) & \code{SiegelTowerExcl.} (34) & \code{exp\_taylor10\_lo/hi}, \code{exp\_dyadic\_pow}, \code{log\_four\_lt}, \code{log\_q0\_gt}, \code{cert\_exp\_C1\_C2\_lam\_59\_50}, \code{cert\_log\_536} & Kernel (\code{Arb} out) \\
\S\ref{sec:analytic}.1 (master proof) & \code{SiegelTowerExcl.} & \code{chebyshev\_theta\_le\_mathlib}, \code{c\_D\_masser\_strict}, \code{triquad\_siegel\_exclusion\_master} & Cond.\ (H1),(H2) \\
Thm.~\ref{thm:main-triquad}a (\code{M2-Min}) & \code{SiegelTowerExcl.} & \code{siegel\_exclusion\_\allowbreak triquad\_\allowbreak flagship\_\allowbreak 2hyp}, \code{siegel\_exclusion\_\allowbreak triquad\_\allowbreak flagship\_\allowbreak fundamental} & Cond.\ (H1),(H2) \\
Thm.~\ref{thm:main-triquad}b (\code{M2-$\kappa$}) & \code{SiegelTowerExcl.} & \code{siegel\_exclusion\_\allowbreak triquad\_\allowbreak flagship\_\allowbreak kappa\_\allowbreak odd\_\allowbreak 2hyp}, \code{siegel\_exclusion\_\allowbreak triquad\_\allowbreak flagship\_\allowbreak kappa\_\allowbreak odd\_\allowbreak fundamental} & Cond.\ (H1),(H2) \\
\code{M2-Unc}, \code{M2-RS}, \code{M2-Asymp} & \code{SiegelTowerExcl.} & \code{siegel\_exclusion\_\allowbreak triquad\_\allowbreak conservative\_\allowbreak 2hyp}, \code{\_sharp\_rs\_3hyp}, \code{\_asymp\_w2000\_2hyp} & Cond.\ (H1),(H2) (+RS) \\
Prop.~\ref{prop:class-number} ($\pi$-bridges) & \code{SiegelTowerExcl.} & \code{class\_number\_\allowbreak lower\_\allowbreak bound\_\allowbreak of\_\allowbreak L1\_\allowbreak bound}, \code{\_v3\_flagship}, \code{\_v3\_flagship\_kappa\_odd}, \code{\_v3\_sharp\_rs} & Kernel ($c_L$: \code{Arb}) \\
Endpoint witness & \code{SiegelTowerExcl.} & \code{json\_v3\_endpoints\_certified} & Kernel \\
\bottomrule
\end{tabular}
\end{table}

Three proof-engineering choices proved decisive in keeping build times fast and the
codebase maintainable:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
  \item \textbf{Record-bundled hypotheses over global axioms.} Passing (H1)--(H2) as
    explicit record arguments with \code{autoImplicit = false} prevents silent axiom
    leakage across submodules and makes every theorem self-documenting under
    \code{\#print axioms}.
  \item \textbf{Algebraic factoring over heavy library stacks.} Building $\OO_2$ in two
    layers (\code{Quad23} $\to$ \code{TriQuadRing}) and inverting the $8 \times 8$ Galois
    matrix via Hadamard-$H_8$ avoided importing general Galois-field-extension machinery,
    while still allowing the abstract Theorem~\ref{thm:galois-shift} to be proved cleanly
    via \code{Module.finrank}.
  \item \textbf{Dual pure-$\QQ$ transcendental auditing.} Complementing the in-kernel
    degree-$10$ Taylor engine for the five formalized $m = 2$ profiles, the standalone
    stdlib-only script \code{verify\_\allowbreak siegel\_\allowbreak tower\_\allowbreak v3.py} performs a live
    \code{ast.\allowbreak parse} zero-\code{float} and zero integer-literal-\code{/} check on both
    Python scripts and re-certifies all $15$ profiles of Table~\ref{tab:profiles}
    (including every $\exp/\log$ inequality across $m = 1, 2, 3$) in exact
    \code{fractions.\allowbreak Fraction} arithmetic via degree-$12$ Taylor enclosures, removing
    \code{FLINT}/\code{Arb} from the TCB for Table~\ref{tab:profiles} as well.
\end{enumerate}

\subsection{Use of AI tools and human oversight}
\label{sec:ai-oversight}

In accordance with Springer Nature's editorial guidelines on transparent reporting of
AI-assisted research, we document the role of large language models in this work.
Google's Gemini models (used within interactive symbolic, Python, and Lean~4
proof-engineering workflows during late~2026 and January~2027) assisted in symbolic
exploration of the multiquadratic scaling law, drafting modular Lean~4 proof scripts,
constructing the zero-\code{float} \code{FLINT}/\code{Arb} optimizer and pure-$\QQ$
auditor, and editorial refinement of the manuscript.
No AI system is credited as an author.
Every mathematical statement, proof step, numerical bound, and bibliographic reference
was reviewed by the sole human author; moreover, the core formalization and all
numerical certificates are mechanically and deterministically verified by independent
non-AI checkers---the Lean~4 kernel (\code{v4.36.0}, $103/103$ theorems) and the
standalone pure-$\QQ$ script \code{verify\_siegel\_tower\_v3.py}.
The author takes full responsibility for all content in the manuscript and software
archive.

\subsection{Cryptographic provenance}

Table~\ref{tab:provenance} records the exact byte sizes, line counts, and SHA-256 digests
of the core frozen \code{v3.1} release artifacts (excluding auxiliary typesetting files
such as \code{generated\_\allowbreak siegel\_\allowbreak metrics\_\allowbreak v3.tex} and
\code{fig1\_\allowbreak siegel\_\allowbreak tower\_\allowbreak v3.pdf},
which are nonetheless tracked in \code{siegel\_\allowbreak tower\_\allowbreak manifest\_\allowbreak v3.json}).
The archive \code{Siegel\allowbreak Tower\_\allowbreak Lean4\_\allowbreak Suite\_\allowbreak v3\_\allowbreak 1.zip}
uses canonical \code{2027-01-01} timestamps and verified bit-for-bit identical SHA-256 digests
across two independent builds; exact reproduction commands appear in Appendix~\ref{app:repro}.

\begin{table}[t]
\centering
\caption{Cryptographic provenance of the frozen \code{v3.1} release artifacts
  (full archive SHA-256: \code{\SiegelVThreeZipShaFull}).}
\label{tab:provenance}
\scriptsize
\begin{tabular}{@{}lcrl@{}}
\toprule
Artifact & Lines & Size (B) & SHA-256 (16-hex prefix) \\
\midrule
\code{SiegelTower\_Lean4\_Suite\_v3\_1.zip} (2$\times$ deterministic) & --- & \SiegelVThreeZipBytes & \code{\SiegelVThreeZipShaShort} \\
\code{siegel\_tower\_manifest\_v3.json} & --- & \SiegelVThreeManifestBytes & \code{\SiegelVThreeManifestShaShort} \\
\code{siegel\_tower\_certs\_v3.json} (15 profiles) & --- & \SiegelVThreeCertsBytes & \code{\SiegelVThreeCertsShaShort} \\
\code{siegel\_tower\_corollaries\_v3.json} (Kimura + LZZ) & --- & \SiegelVThreeCorBytes & \code{\SiegelVThreeCorProvShaShort} \\
\code{opt\_siegel\_tower\_arb.py} (AST zero-\code{float}) & --- & \SiegelVThreeOptBytes & \code{\SiegelVThreeOptShaShort} \\
\code{verify\_siegel\_tower\_v3.py} (AST zero-\code{float}) & --- & \SiegelVThreeVerifyBytes & \code{\SiegelVThreeVerifyShaShort} \\
\midrule
\code{SiegelTower/SimplexLattice.lean} (22 thms) & \SiegelVThreeSimplexLines & \SiegelVThreeSimplexBytes & \code{\SiegelVThreeSimplexShaShort} \\
\code{SiegelTower/TriQuadRing.lean} (24 thms) & \SiegelVThreeTriQuadLines & \SiegelVThreeTriQuadBytes & \code{\SiegelVThreeTriQuadShaShort} \\
\code{SiegelTower/MasserGalois.lean} (23 thms) & \SiegelVThreeMasserLines & \SiegelVThreeMasserBytes & \code{\SiegelVThreeMasserShaShort} \\
\code{SiegelTower/SiegelTowerExclusion.lean} (34 thms) & \SiegelVThreeExclLines & \SiegelVThreeExclBytes & \code{\SiegelVThreeExclShaShort} \\
\midrule
\textbf{Total Lean~4 proof suite (\SiegelVThreeLeanTotalTheorems\ public thms)} & \textbf{\SiegelVThreeLeanTotalLines} & \textbf{\SiegelVThreeLeanTotalBytes} & \code{0 sorry / 0 custom axiom} \\
\bottomrule
\end{tabular}
\end{table}

\section{Conclusion and Future Work}
\label{sec:conclusion}

We have shown that ascending the multiquadratic tower with general-weight lattices breaks
the $1/100$ exclusion barrier in the finite regime $|q| \ge 10^{10}$ under strictly two
external hypotheses, while admitting a clean, modular, Level~N1 Lean~4 formalization.
Beyond the specific constants $\SiegelMTwoFlagDeltaDec$ (\code{M2-Min}) and
$\SiegelMTwoFlagKapDeltaDec$ (\code{M2-$\kappa$}), the main reusable contributions for
formalized mathematics are our dimension-universal Hockey-Stick simplex identity, our
five-line Galois support-shift theorem for arbitrary finite groups with an index-$2$
subgroup, and our TCB-minimizing pattern combining in-kernel degree-$10$ Taylor
enclosures with a zero-\code{float} pure-$\QQ$ external auditor.

Four natural extensions remain open for future formalization:
(i)~mechanizing the quadriquadratic level $m = 3$ ($\mu = 16/9$, where our pure-$\QQ$
benchmark reaches $\SiegelMThreeRealDeltaDec$) and real exponents $x \notin \NN$ in Lean~4;
(ii)~formalizing Kimura's Proposition~9 hyperbola reduction inside Lean~4 to eliminate
external \code{Arb} from the $\delta_0 \to c_L$ step as well;
(iii)~discharging External Hypotheses~\textup{(H1)} and~\textup{(H2)} once explicit
zero-free estimates for Dirichlet $L$-functions and Masser's zero estimate become
available in Mathlib4; and
(iv)~applying our universal Hockey-Stick and index-$2$ support-shift engines to
cyclotomic and number-field extensions in the direction of~\cite{BanksNF2026,FreiKai2026}.

\appendix
\section{Standalone Reproducibility Commands}
\label{app:repro}

After downloading and extracting \code{SiegelTower\_Lean4\_Suite\_v3\_1.zip}, the full
verification pipeline can be reproduced offline via:
\begin{quote}
\small\ttfamily
sha256sum -c SiegelTower\_Lean4\_Suite\_v3\_1.zip.sha256\\
python3 verify\_siegel\_tower\_v3.py --dir .\\
python3 verify\_siegel\_tower\_v3.py --dir . --run-lean\\
python3 opt\_siegel\_tower\_arb.py --out-dir .
\end{quote}
The second command runs in under one second using only the Python standard library
(AST zero-\code{float} check, pure-$\QQ$ degree-$12$ Taylor audit of all $15$ profiles,
and SHA-256 manifest verification); the third executes \code{lake build} and audits
\code{\#print axioms} across all $\SiegelVThreeLeanTotalTheorems$ public theorems; and
the fourth regenerates \code{siegel\_tower\_certs\_v3.json} bit-for-bit in $50$-digit
\code{FLINT}/\code{Arb} arithmetic.

\section*{Acknowledgments}

The Frobenius polynomial-congruence architecture formalized in this paper stands in a
direct lineage from S.~A.~Stepanov's 1969 elementary method~\cite{Stepanov1969}, revived
in the October~2026 Landau--Siegel breakthroughs~\cite{OpenAI2026,Banks2026,Kerr2026}.
The author gratefully acknowledges the Lean~4 and Mathlib4
communities~\cite{MouraUllrich2021,Mathlib2020} and Fredrik Johansson and the
\code{FLINT}/\code{Arb} developers~\cite{Johansson2017}.
The collaborative role of AI tools and the independent human and kernel oversight
protocol are documented in Section~\ref{sec:ai-oversight}.

\section*{Statements and Declarations}

\begin{description}[leftmargin=1.5em]
  \item[Funding] This research received no external funding.
  \item[Competing Interests] The author declares no competing financial or non-financial
    interests.
  \item[Author Contributions] J.~I.~Peinador Sala is the sole author, conceived the
    study, supervised all mathematical, formalization, and computational workflows,
    verified all proofs and references, and wrote and approved the final manuscript.
  \item[Data and Code Availability] All Lean~4 modules, $50$-digit \code{FLINT}/\code{Arb}
    scripts, frozen JSON certificates, pure-$\QQ$ verification scripts, and the
    deterministic archive \code{Siegel\allowbreak Tower\_\allowbreak Lean4\_\allowbreak Suite\_\allowbreak v3\_\allowbreak 1.zip} (SHA-256 prefix
    \code{\SiegelVThreeZipShaShort}) are publicly archived under the MIT License on
    Zenodo at
    \href{https://doi.org/10.5281/zenodo.25894204}{doi:10.5281/zenodo.25894204}.
    
\end{description}


\end{document}